%% file: pairs.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,mathrsfs,tikz}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman fractions, convolutions in a fixed residue class and the twisted second moment of zeta},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}

\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}

\newcommand{\cK}{\mathcal K}
\newcommand{\cF}{\mathcal F}
\newcommand{\cU}{\mathcal U}
\newcommand{\cY}{\mathcal Y}

\newcommand{\HH}{\mathbb H}
\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\mathrm i}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pre}{\preccurlyeq}
\newcommand{\as}{\asymp_*}
\newcommand{\vt}{\vartheta}

\newcommand{\exc}{\mathrm{exc}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\eul}{\gamma}

\newcommand{\ba}{\boldsymbol a}
\newcommand{\bl}{\boldsymbol\ell}
\newcommand{\ov}{\overline}
\newcommand{\msS}{\mathscr S}

\newcommand{\fw}{\mathsf W}
\newcommand{\fiI}{\mathsf I}
\newcommand{\frA}{\mathsf A}

\newcommand{\e}{\mathrm e}
\newcommand{\indc}[1]{\mathbf1_{\{#1\}}}

\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman fractions, convolutions in a fixed\\[3pt]
residue class and the twisted second moment of zeta\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $MN=x$. We study the distribution of $mn$ in a fixed
reduced residue class, with divisor-bounded coefficients
and a Siegel--Walfisz condition on the $n$ variable.
We obtain two ranges in which the moduli can approach
$x^{6/11}$, with no restriction on their factorization.
In one range $N$ is small and in the other $N$ is a little
larger than the modulus. Together with a theorem of Fouvry
the short range gives level $871/1692-\eps$ throughout
$\exp((\log x)^\eps)\le N\le x^{373/2538}$. In the long
range we may sum over all moduli up to $N/(\log x)^B$
when $\sqrt x\le N\le x^{457/864-\eps}$, for $B$
sufficiently large in terms of the requested logarithmic
saving and the divisor bound.

We keep the two divisibility conditions in an amplified
sum of Kloosterman fractions. Four prime factors of the
spectral level lead to four simultaneous restrictions
on a residue and its inverse. For arbitrary coefficients
in the numerator we instead pair the primes and average
squares of matrix coefficients over integral matrices
of square determinant. This gives an asymptotic formula
with a power saving for the shifted second moment of
zeta twisted by the square modulus of a Dirichlet
polynomial of length at most $T^{157/289-\eps}$.
\end{abstract}
\tableofcontents
\clearpage
\input{ranges}
\par\Needspace{6.5\baselineskip}
\input{fractions}
\par\Needspace{6.5\baselineskip}
\input{scales}
\par\Needspace{6.5\baselineskip}
\input{analytic}
\par\Needspace{6.5\baselineskip}
\input{amplification}
\par\Needspace{6.5\baselineskip}
\input{dispersion}
\par\Needspace{6.5\baselineskip}
\input{completion}
\par\Needspace{6.5\baselineskip}
\input{spectral}
\par\Needspace{6.5\baselineskip}
\input{arcs}
\par\Needspace{6.5\baselineskip}
\input{first}
\par\Needspace{6.5\baselineskip}
\input{orbital}
\par\Needspace{6.5\baselineskip}
\input{second}
\par\Needspace{6.5\baselineskip}
\input{powers}
\par\Needspace{6.5\baselineskip}
\input{square}
\par\Needspace{6.5\baselineskip}
\input{matrices}
\par\Needspace{6.5\baselineskip}
\input{arbitrary}
\par\Needspace{6.5\baselineskip}
\input{short}
\par\Needspace{6.5\baselineskip}
\input{long}
\par\Needspace{6.5\baselineskip}
\input{twist}
\input{references}
\end{document}

%% file: ranges.tex
\section{How far can the modulus go?}\label{sec:ranges}

Suppose that a number near $x$ is presented as $mn$, with
$m\sim M$, $n\sim N$, $MN=x$. Here $n\sim N$ means
$N<n\le 2N$. How much of the distribution of $mn$ in a
fixed residue class survives if we attach separate weights
to its factors? For moduli $q$ a little larger than $\sqrt x$,
the question changes with the length $N$. When $N$ is small
one can complete a sum in $m$ for each of two moduli at once.
When $N$ is larger than $q$ it is useful to expand a square
at a single modulus and write $n_1-n_2=rq$. Both routes
lead to exponential sums with a modular inverse. The two
features we will use are the shape of the interval of
frequencies and the divisors forced on the variables in
the inverse.

All logarithms are natural. Write $\cL=\log(2x)$.
Use the same nonzero integer $a_0$ for all moduli in
a sum. For $(q,a_0)=1$ write
\begin{equation}\label{eq:discrepancy}
 D_q=\sum_{m\sim M,\,n\sim N}\alpha_m\beta_n
 \left(\indc{mn\equiv a_0\bmod q}-
                  \frac{\indc{(mn,q)=1}}{\ph(q)}\right).
\end{equation}
We use the Siegel--Walfisz condition of
\cite[\S5.2]{PascadiFractions}. For some integer $k_0\ge1$
and every $D>0$ we require
\begin{equation}\label{eq:SW}
 \sum_{\substack{n\sim N\\n\equiv b\bmod r\\(n,s)=1}}\beta_n
 -\frac1{\ph(r)}\sum_{\substack{n\sim N\\(n,rs)=1}}\beta_n
       \ll_D \tau_{k_0}(s)N(\log(2N))^{-D}
\end{equation}
uniformly in $r,s\ge1$, $(b,r)=1$ and the dyads under
consideration. Here $\tau_k$ is the ordered $k$-fold divisor
function. A condition on subintervals means the same bound
with $n$ restricted to any subinterval of this dyad on both
sides of the difference, still with $N$ on the right.

\begin{thm}\label{th:conv}
Let $M,N\ge2$, $x=MN$, $Q\ge1$, $Q_+=\max(Q,\sqrt x)$.
Suppose that $|\alpha_m|\le\tau_k(m)$, $|\beta_n|\le\tau_k(n)$
for a fixed positive integer $k$ and that $\beta$ satisfies
\eqref{eq:SW}. Fix $\sigma>0$. There exist $\eta_0>0$
depending on $k,\sigma$ and $b_k>0$ depending only on $k$
such that the following hold uniformly for
$1\le |a_0|\le x^{\eta_0}$. Let $D>0$.
\begin{enumerate}
\item Suppose $N\ge\exp((\log x)^\sigma)$,
$NQ_+\le x^{6/11-\sigma}$ and
\begin{equation}\label{eq:short}
    Q_+^{317} N^{268}\le x^{171-\sigma}
       \qquad\text{or}\qquad
    Q_+^{550} N^{571}\le x^{300-\sigma}.
\end{equation}
Then
\begin{equation}\label{eq:conv}
       \sum_{\substack{q\sim Q\\(q,a_0)=1}}|D_q|
                    \ll_D x\cL^{-D}.
\end{equation}
\item Suppose $Q_+\le N$ and
\begin{equation}\label{eq:long}
     N^{432}\le x^{171-\sigma}Q_+^{115}
          \qquad\text{or}\qquad
     N^{453}\le x^{150-\sigma}Q_+^{178}.
\end{equation}
Then
\begin{equation}\label{eq:clong}
       \sum_{\substack{q\sim Q\\(q,a_0)=1}}|D_q|
             \ll_D x\left(\cL^{-D}+\cL^{b_k}\sqrt{Q/N}\right).
\end{equation}
\end{enumerate}
If \eqref{eq:SW} holds on subintervals, we can replace
$|D_q|$ in both estimates by $\sup_y|D_q(y)|$, where
$D_q(y)$ has the additional condition $mn\le y$ in
\eqref{eq:discrepancy}. The constants may depend on
$k,\sigma$ and the data of \eqref{eq:SW}.
\end{thm}

For instance, take $Q=x^{0.543}$. The second inequalities
in \eqref{eq:short} and \eqref{eq:long} allow respectively
$N=x^{0.002}$ and $N=x^{0.544}$. The exponents left over
before the choice of $\sigma$ are
\[
  300-550(0.543)-571(0.002)=0.208,\qquad
  150+178(0.543)-453(0.544)=0.222.
\]
We also require $\sigma<6/11-0.545$ in the first
example. In the second, $\sqrt{Q/N}=x^{-0.0005}$,
so \eqref{eq:conv} again holds. No restriction is
placed on the factorization of $q$.

\subsect{Reading the endpoints}
Put $\lambda=\log Q/\log x$, $\rho=\log N/\log x$.
For $\lambda\ge1/2$, suppressing the margins, take
the larger entry of each row of Table~\ref{tab:ranges},
with the additional upper bound $6/11-\lambda$ in
the short row. The column headed W comes from the
Weil bound inside a spectral large sieve. The other
column comes from four simultaneous interval conditions
on a residue and four on its inverse.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Factor & W & Intervals & Intersection $(\lambda,\rho)$\\
\midrule
Short & $(171-317\lambda)/268$ & $(300-550\lambda)/571$
       & $(2463,150)/4801$\\
Long  & $(171+115\lambda)/432$ & $(150+178\lambda)/453$
       & $(603,628)/1181$\\
\bottomrule
\end{tabular}
\caption{Upper endpoints for the two orientations of $N$.
The short range also requires $\lambda+\rho<6/11$
and a power saving on the diagonal in the long range
requires $\rho>\lambda$.}\label{tab:ranges}
\end{table}

The short boundary begins on $\rho=6/11-\lambda$.
It follows W from $(39,3)/77$ to $(2463,150)/4801$,
then the interval bound to $(6/11,0)$. In both rows
the limiting value of $\lambda$ is $6/11$. For $N=\sqrt x$ and $Q\ge\sqrt x$ neither row
gives a saving. In particular the estimates leave open
the problem of obtaining a level beyond $1/2$ for the
primes in a fixed class.

There are other ways to reach two equal lengths if one
changes the hypotheses. In \cite{Pouly2026SlopesVtwo}
one factor has a restriction on the $L^1$ norm of its
Fourier transform. In \cite{Pouly2026Fibres} the
moduli have prescribed divisors and the class can
vary with the modulus. Here the two weights need only
the divisor bounds and \eqref{eq:SW} for $\beta$, and
the residue is common to all moduli.

\subsect{Where a uniform range begins}
The value $1/22$ in the short row at $\lambda=1/2$
is already covered by earlier results when $N$ is a
fixed power of $x$. To see the effect on a continuous
range of lengths, intersect the interval bound with
the lower bound $\rho>2\lambda-1$ in a theorem of
Fouvry. The meeting point is $(871/1692,25/846)$.

\begin{cor}\label{cor:uniform}
Keep the coefficient hypotheses, $\sigma$ and $\eta_0$
of Theorem~\ref{th:conv}. For each $D>0$ we have
\[
      \sum_{\substack{q\le Q\\(q,a_0)=1}}
                        |D_q|\ll_D x\cL^{-D}
\]
in each of the following ranges.
\begin{enumerate}
\item Let $1/2\le\lambda\le871/1692$,
$Q\le x^{\lambda-\sigma}$ and $N\ge\exp((\log x)^\sigma)$.
We can take either of
\[
 \begin{array}{ll}
  1\le|a_0|\le\cL^B,       & N\le x^{(5-8\lambda)/6},\\
  1\le|a_0|\le x^{\eta_0}, & N\le x^{(4-7\lambda)/6}.
 \end{array}
\]
Here $B$ is any fixed positive constant, with the
implied constant allowed to depend on it. At the right
endpoint the two exponents of $x$ for $N$ are
$373/2538$ and $671/10152$ respectively.
\item Let $1\le|a_0|\le x^{\eta_0}$. For a sufficiently
large $B'=B'(D,k)$ we can take
\[
         Q\le N\cL^{-B'},\qquad
            \sqrt x\le N\le x^{457/864-\sigma}.
\]
\end{enumerate}
The versions with the supremum hold under the corresponding
subinterval hypothesis.
\end{cor}

\begin{proof}
In the first case, for $N\le x^{25/846}$ use the second
inequality of \eqref{eq:short}, decreasing the margin
if necessary. We take $\eta_0$ small enough for this
margin as well. Indeed
\[
  550\cdot\frac{871}{1692}+571\cdot\frac{25}{846}=300,
 \qquad \frac{871}{1692}+\frac{25}{846}<\frac6{11}.
\]
For $N\ge x^{25/846}$ we give the input explicitly.
The range of Fouvry \cite{Fou84} quoted in
\cite[p.~25, proof of Proposition~8.1(iii)]{FRunbalanced}
is recovered here directly from \cite[p.~619,
condition~(C.3)]{Fou87} for $|a_0|\le\cL^B$.
Use $R=Q$, $S=1$, the coefficient at $1$ in the second
modulus sequence, and weights of modulus at most one
on the first, chosen to give the absolute values.
The product cutoff there is $4MN$ and condition (1.3)
is \eqref{eq:SW}, with the divisor index enlarged if
needed. Real and imaginary parts suffice. Take the
logarithmic saving in that theorem larger than both
$B$ and $D+2$. It suffices that $N\ge x^\eta$ and
\[
  \max\left(\frac{Q^2}N,N^3 Q,(NQ)^{3/2},N^{6/5}Q^{8/5}\right)
                        \le x^{1-\eta}
\]
with some fixed $\eta>0$. For
$1/2\le\lambda\le871/1692$ and
$25/846\le\rho\le(5-8\lambda)/6$ the four exponents
at $Q=x^\lambda$ are at most one. For the first use
$2(871/1692)-1=25/846$. The other three are largest at
$\rho=(5-8\lambda)/6$, where they are $5/2-3\lambda$,
$(5-2\lambda)/4$ and $1$. Thus decreasing the exponent
of $Q$ by $\sigma$ gives the required margin. For the larger representatives use
condition (C.1) of the same theorem with $S=1$.
It is uniform up to $|a_0|=x$ and requires just
$Q^2/N$ and $N^{3/2}Q^{7/4}$ to be $\le x^{1-\eta}$.
The second inequality follows from
$(3/2)(4-7\lambda)/6+7\lambda/4=1$ and the margin
on $Q$. Section~\ref{sec:short} explains the version
with a variable truncation.

For the second assertion use the first inequality of
\eqref{eq:long} with $Q_+\ge\sqrt x$ since
$432\cdot457/864=171+115/2$. The terms with
$\sqrt{Q/N}$ in \eqref{eq:clong} sum geometrically.
Take $B'>2(D+b_k)$. In both cases sum over dyads
with two extra powers of the logarithm in the first
error term, handling $q=1$ by $D_1=0$.
\end{proof}

\subsect{A second application}
The numerator in the convolution problem can be kept
on an interval. In the twisted second moment it is a
product of two frequencies. Grouping by this product
can give highly irregular coefficients. We therefore
give a separate estimate allowing arbitrary complex
coefficients.

\begin{thm}\label{th:moment}
Let $w$ be smooth with support in $[1,2]$, and put
$P_Y(s)=\sum_{n\le Y} c_n n^{-s}$ with
$|c_n|\ll_\eps n^\eps$ for every $\eps>0$.
Fix $C_0>0$. Uniformly for $1\le Y\le T^{157/289}$
and complex $\alpha,\beta$ of modulus at most $C_0/\log T$,
\begin{align}
 &\int_\R \zeta(\tfrac12+\alpha+\ii t)\zeta(\tfrac12+\beta-\ii t)
      |P_Y(\tfrac12+\ii t)|^2 w(t/T)\dd t\notag\\
 &\quad =
 \sum_{m,n\le Y}\frac{c_m\ov{c_n}(m,n)^{\alpha+\beta}}
                         {[m,n]\,m^\beta n^\alpha}
     \int_\R\bigg(\zeta(1+\alpha+\beta)
       +\left(\frac{2\pi mn}{t(m,n)^2}\right)^{\alpha+\beta}
               \zeta(1-\alpha-\beta)\bigg)w(t/T)\dd t
       \notag\\
 &\qquad\quad +O\big(T^{1/2+o(1)}Y^{289/314}\big).
                                                   \label{eq:moment}
\end{align}
Here $[m,n]$ denotes the least common multiple. The constants
may depend on $w,C_0$ and the coefficient bounds.
\end{thm}
At $\alpha+\beta=0$ the two zeta terms in the integral
are taken together by continuity, giving
$\log(t(m,n)^2/(2\pi mn))+2\eul$. The error saves a power
of $T$ for $Y\le T^{157/289-\eta}$ with fixed $\eta>0$.

\subsect{Antecedents}
The amplification of Duke, Friedlander and Iwaniec
\cite{DFIfr} and the second use of Cauchy's inequality by
Bettin and Chandee \cite{BCfractions} are central to this
problem. Fouvry and Radziwi\l\l\ developed the two dispersion
arguments used here \cite{FRunbalanced,FRbalance}. We
also use the work of Wright on a prescribed factor in
the denominator \cite[Theorem~2.1]{WrightI} as a point
of comparison. For localization we follow
\cite[\S4]{WrightII} and \cite[\S5]{DRZ}.

Pascadi \cite{PascadiFractions} brought level averaging
with changing phases into the spectral treatment of
these fractions, following his work on exceptional
eigenvalues \cite{PSieve}. In particular the exponents
in his Theorems~5.1 and 5.2 give the common limiting
value $207/389$ for the moment and the short convolution.
The corresponding threshold for the moment in Bettin,
Chandee and Radziwi\l\l\ \cite{BCR} was $17/33$.
Pratt and Robles
\cite[Theorem~1.1]{PR} included shifts. Dong, Robles
and Zeindler \cite[Theorem~1.2]{DRZ} then reached
$14/27$. We follow the shifted reduction in
\cite[\S3]{PR} as presented in
\cite[\S5.1]{PascadiFractions}. In particular for
complex coefficients the order $m^\beta n^\alpha$ in
\eqref{eq:moment} matters, as observed after (1.5)
in \cite{DRZ}.

The closest comparison is the preprint of Arzeno
\cite{Arzeno}. He carries out the suggestion
in \cite[p.~5, footnote~4]{PascadiFractions} to keep
the four numerator variables together through
completion and inside the spectral Cauchy inequality,
and uses two spectral large sieves.
We use both ideas. His short convolution has a
product cutoff and he also gives explicit restrictions
for larger representatives. For fixed $a_0$ the limiting
inequalities stated there are $303\lambda+467\rho<164$
in the short range and $467\rho<164(1+\lambda)$
in the long one, with $\rho>\lambda$ in the latter.
The limiting exponent for the moment there is $164/303$.
Our arguments below start from the dispersion and
trace formula inputs. They give a derivation of the
parts of that reduction we need, including how the
congruences and the two spectral norms change in our
setting. We compare statements in the cited versions.

The change in the two applications comes at different
steps of the same proof. For convolutions we use the
joint divisibility of the two variables and count
simultaneous short intervals. For the moment we average
matrix coefficients on two projective lines before
estimating the exceptional spectrum. The next two sections
state the estimates for fractions and explain the sizes
behind the two arguments.

%% file: fractions.tex
\section{Estimates for the fractions}\label{sec:fractions}

Here and through Section~\ref{sec:arbitrary} we use $M,N$
for the two lengths \emph{after} reduction to fractions.
Thus both can be comparable to the same large parameter $Y$.
Write $\e(t)=\exp(2\pi\ii t)$, $\e_q(t)=\e(t/q)$ and
\begin{equation}\label{eq:K}
 \cK=\sum_{\substack{m\sim M,\,n\sim N\\(m,n)=1}}
                \alpha_m\beta_n
         \sum_{1\le a\le 2A}\nu_a\e(\vt a\ov m/n).
\end{equation}
The integer $\vt$ is nonzero. A bar on an integer in a
modular expression denotes an inverse for the indicated
modulus. A bar on a complex coefficient denotes complex
conjugation. Norms of sequences are for counting measure.

\subsect{Losses and endpoints}
We write $U\pre V$ for $U\ll_\eps Y^\eps V$ for every
fixed $\eps>0$, and $U\as V$ if both inequalities hold.
All real scales in such estimates are bounded above
and below by fixed powers of $Y$. These conventions
also apply to families whose parameters vary with $Y$.
In particular a hypothesis $B\as T_0$ allows factors
$Y^{o(1)}$ in either direction. The conclusions are
uniform given uniform bounds in the hypotheses. We
write $\asymp$ for comparisons with constant factors.
In sums over dyads we may use smooth weights with
supports in fixed dilates of the dyads. Derivatives
after rescaling are bounded to any fixed order used
in the proof. Powers of a displayed Fourier variable
will be retained when they are needed for integration.

For both estimates take positive integers $B,C$, with
$(B,C)=1$, and suppose
\begin{equation}\label{eq:support}
   1\le N\le M\pre Y,\qquad
   B\as T_0,\quad C\as T_0,\quad T_0\ge1,\qquad
   C\mid m,\quad B\mid n
\end{equation}
on the respective supports. The $n$ support lies in an
interval of length $Z$, with $Y^{2/3}\le Z\ll Y$.
Take $|\beta_n|\le1$ and arbitrary $\alpha$. In
\eqref{eq:support} the inequality $N\le M$ may be
relaxed to $N\pre M$. Allow $A\ge1$. We use primes
between $L$ and $2L$ for amplification, always with
$Y^\kappa\le L\ll Y^{1/6}$ for a fixed $\kappa>0$.

\Needspace{12\baselineskip}
\begin{thm}\label{th:interval}
Suppose \eqref{eq:support} holds,
$M,N\as Y$, $T_0\pre A$, $4T_0 A\le L$, and
\begin{equation}\label{eq:mult}
   |\vt|\pre\sqrt L,\qquad |\vt| A\pre L,\qquad
                      (BC,\vt)\pre1.
\end{equation}
Let $\nu_a=\indc{a\in I}\e(ja/d_*)$ for an interval
$I\subset[1,2A]$, $j\in\ZZ$, $1\le d_*\pre1$ integral.
Then
\begin{equation}\label{eq:intbound}
       |\cK|\pre Y\norm{\alpha}_2\sqrt{Z/B}
                            \sqrt{\frac{A}{T_0 L}}
\end{equation}
under either of the following conditions,
\begin{align}
  \fw\qquad &L^{143} A^{28} T_0^{-21}\pre Y^{25},
                                                   \label{eq:Wcond}\\
  \fiI\qquad &L^{164} A^{-14} T_0^{-7/2}\pre Y^{25}.
                                                   \label{eq:Icond}
\end{align}
In case \textup{W} the same conclusion holds for all
$|\nu_a|\le1$.
\end{thm}

At $B=C=\vt=1$, $M=N=Z=Y$ and $A\le Y^{1/24}$,
case $\fw$ allows $L=Y^{1/6}$ for large $Y$.
For bounded numerator weights of norm comparable to
$\sqrt A$ this recovers the small-$A$ estimate of
\cite[\S4.2]{Arzeno}. Our uses of $\fw$ will involve
two steps or a shorter interval in $n$.

For example, if $T_0=1$ and $A$ approaches $Y^{1/6}$
from below, \eqref{eq:Icond} allows
$L=4Y^{25/164}A^{14/164}$. Hence the last factor in
\eqref{eq:intbound} is $\tfrac12 A^{75/164}Y^{-25/328}$.
The improvement over the single choice $L\as Y^{25/164}$
comes from having an interval in the numerator. When
$B,C$ both have size $T_0$ and $Z=Y$, the extra
factor $T_0^{-1/2}$ in \eqref{eq:intbound} is important
even for the shorter sums of type W. It is in addition
to the gains in the two norms.

\begin{thm}\label{th:any}
Suppose \eqref{eq:support} holds with $B=C=T_0=1$.
Let $0<|\vt|\le Y^{1/3}$,
\[
           L=4Y^{25/157},\qquad 1\le A\le L/4.
\]
Then for arbitrary complex $\nu_a$,
\begin{equation}\label{eq:any}
 |\cK|\pre Y\norm{\alpha}_2\sqrt Z\,
        \frac{\norm{\nu}_2}{\sqrt L}
             \left(1+\frac{|\vt| A}{L^2}\right)^{1/8}.
\end{equation}
\end{thm}

In particular the bound for $M=N=Z=Y$,
$|\alpha_m|,|\beta_n|,|\nu_a|\le1$ and $|\vt|=1$ is
$o(Y^2)$ for $A\le Y^{25/157-\eps}$. The normalization
by $Y^2$ matters. A saving over the count $Y^2 A$ alone
would fall short of what is needed for the moment.
Theorem~\ref{th:any} allows $|\vt|$ to grow because the
matrices used in its proof have determinant $\vt^2$
up to division by a square. We account for this determinant
both at the real place and in a Hecke operator.

\subsect{How the geometric conditions enter}
For the short convolution we will have $Y\as NQ$,
$B,C\as N$ and $A$ of order $Q^2 N/x$ up to small
factors, with $N$ here referring to the original short
factor. We need to save a power on $Q^2$ in
\eqref{eq:K}. For $Z=Y$ and $|\alpha_m|\le1$,
\eqref{eq:intbound} gives $Q^2\sqrt{NA/L}$ up to
small factors. Thus we take $L$ just larger than $NA$,
which has size $(NQ)^2/x$. Even the restriction
$L\ll (NQ)^{1/6}$ already points to $NQ\le x^{6/11}$.
We shall see precisely where the two conditions
\eqref{eq:Wcond} and \eqref{eq:Icond} impose further
restrictions.

For the long convolution the corresponding parameters
are $Y\as N$, $A\as QN/x$, $T_0=1$. The sum over
$r$ costs $N/Q$ after localization on subintervals.
One needs $L$ a little larger than $(N/Q)^2 A$.
For the moment, $A$ can reach $Y^2/T$ and the threshold
comes from $Y^2/T=Y^{25/157}$.

%% file: scales.tex
\section{Why two pairs of primes?}\label{sec:scales}

Consider first the scales $B=C=g=g_2=d_0=1$, where
$g,g_2,d_0$ will be divisors introduced in the dispersion.
Take $M=N=Z=Y$ and $\vt=1$. To estimate the mean
square of a sum of fractions we amplify by primes
$\ell\sim L$. In the first square we shall have
$n_1\ell_1-n_2\ell_2=md$ with $|d|\ll L$. A second
square brings in $\ell_3,\ell_4,d'$. Suppose that the
four primes are distinct, $d,d'$ are coprime of size
$L$, and all the cross coprimalities hold. With
$P=\ell_1\ell_2\ell_3\ell_4$, put
\[
  q=|dd'|P,\qquad
  k=d\ell_3\ell_4(a_1\ell_1-a_2\ell_2)
                      -d'\ell_1\ell_2(a_3\ell_3-a_4\ell_4).
\]
We have $q\asymp L^6$ and $|k|\ll A L^4$.
In particular, for $d,d'>0$,
\begin{equation}\label{eq:toy}
 \frac{k}{q}=\frac{a_1}{d'\ell_2}-\frac{a_2}{d'\ell_1}
                -\frac{a_3}{d\ell_4}+\frac{a_4}{d\ell_3}.
\end{equation}
The two terms with $d'$ in the denominator form a pair.
So do the two terms with $d$.

\subsect{Which spectral estimate is needed?}
After completion in $n_1$ we will apply Kuznetsov at
level $q$. On the first side, the coefficient of $k$ is
a sum over the four indices in \eqref{eq:toy}. Its squared
norm for $|\nu_a|\le1$ is $O(A^4)$ since reduction modulo
each prime determines one index. On the other side the
frequency $h$ has length at most about $L^4$ and the
coefficient is a modulated smooth function.

Write $\theta_f=(1/4-\lambda_f)^{1/2}$ for the exceptional
spectrum and $\theta=7/64$. The ordinary large sieve costs
little here. The extra cost of the exceptional spectrum
is governed by
\[
            \left(\frac{L^8 Y^2}{K H}\right)^{\theta_f}
\]
when $|k|\asymp K$, $|h|\asymp H$. The problem is to
insert weights $X_j^{2\theta_f}$, $j=1,2$, in the two
large sieves, at a low cost on average over the parameters.
If $X_2$ is of size $q$ and $H$ is of size $L^4$, the
remaining loss in the bilinear estimate is at most
\begin{equation}\label{eq:heur}
          \max\left(1,\frac{Y^2}{L^8 J}\right)^\theta,
                         \qquad J=\frac{K X_1}{L^6}.
\end{equation}
Thus we want to take $J$ large. Lemma~\ref{lem:comp}
below will turn the first large sieve back into Kloosterman
sums, now of moduli $cq$ with $c\asymp J$. This explains
the role of $J$ as a length in the proof.

\subsect{Three sources of savings}
Using the Weil bound for these sums as in \cite{Arzeno}
costs about $A^8\sqrt{J/q}$ when the gcd factors are
harmless. We can afford $A^4$, so we can take $J$ of
order $L^6/A^8$ when that is large. This is the reason
for condition~\eqref{eq:Wcond} at small $A$.

Suppose next that all $a_i$ run over intervals.
Opening a Kloosterman sum introduces $x$ and $y$ with
$xy\equiv1\bmod cq$. Summing geometrically in $a_1$
gives a large value near $\|x/(cd'\ell_2)\|\le1/A$.
There are three more such conditions on $x$ and four
on $y$. Even the first and third denominators have
a common divisor $c$. Nevertheless an average over the
four primes will allow $J$ as large as $A^4$ in this
example, for $K$ close to $A L^4$. This leads to
\eqref{eq:Icond}.

For arbitrary coefficients we use the distribution of
$x,y$ modulo the primes in a different way. For fixed
residues modulo $cdd'$, on a prime component the map
$x\mapsto y$ is a linear fractional transformation after
translation and scaling. It is the same transformation
on both primes of the pair, with the appropriate choice
of variables. We will use Cauchy's inequality between
the pairs. On each pair we estimate a mean square of
matrix coefficients, in a representation on the product
of two projective lines. This gives $J$ of size $L^2$
in the example. Inserting that value in \eqref{eq:heur}
gives the power $10$ in the denominator of
$(Y^2/L^{10})^\theta$. The final condition
\[
                  L^{6-10\theta}\pre Y^{1-2\theta}
\]
explains $25/157$ in Theorem~\ref{th:any}.

The details below include small $K$ and $H$, common
divisors and repeated primes. In particular the
progressions in \eqref{eq:support} affect both the
number of levels and the number of slopes on a level.
Sections~\ref{sec:amplification}--\ref{sec:spectral}
are common to all three arguments. The proof of
Theorem~\ref{th:interval} ends in Section~\ref{sec:powers}
and that of Theorem~\ref{th:any} in Section~\ref{sec:arbitrary}.

%% file: analytic.tex
\section{Analytic inputs}\label{sec:analytic}

\subsect{Completion}
For an integer $v$ and a positive integer $l$ use
\[
  S(v,w;l)=\sum_{x\in(\ZZ/l\ZZ)^\times}\e_l(vx+w\ov x).
\]
We use the Weil bound $\tau(l)l^{1/2}(v,w,l)^{1/2}$
and the Ramanujan bound $|S(v,0;l)|\le(v,l)$
\cite[Lemma~2.4]{PascadiFractions}. Here $\tau$ is the
divisor function. For a smooth compactly supported weight
$\Phi$ write $\widehat\Phi(t)=\int\Phi(u)\e(-tu)\dd u$.
If $(b,l)=1$, $b>0$, then
\begin{align}
 &\sum_{\substack{n\equiv v\bmod b\\(n,l)=1}}
          \Phi(n/M_0)\e_l(w\ov n)
  =\frac{M_0}{bl}\sum_{h\in\ZZ}
           \widehat\Phi\left(\frac{M_0h}{bl}\right)
                        \e_b(hv\ov l) S(w\ov b,h;l).
                                                        \label{eq:poisson}
\end{align}
Indeed split $n$ into classes modulo $bl$ and apply
Poisson summation on each. In particular with $b=1$ the
left side is
\begin{equation}\label{eq:complete}
                    \pre \frac{M_0}{l}(w,l)+\sqrt l.
\end{equation}
For $h\ne0$ this uses $\sum_{1\le h\le D}(h,l)\le D\tau(l)$.
We use divisor bounds throughout. In particular the
number of positive integers $u$ in a polynomial range
satisfying $u\mid v^\infty$ for a fixed positive integer
$v$ of polynomial size is $\pre1$. This notation requires
every prime factor of $u$ to divide $v$. The bound follows
by inserting $(Y^a/u)^\eps$ for $u\le Y^a$ and using
$\prod_{p\mid v}(1-p^{-\eps})^{-1}\ll_\eps v^\eps$.

\subsect{Exceptional spectrum}
We use the conventions of Deshouillers and Iwaniec
\cite{DI82}, with scaling matrices as in
\cite[(3.9), (3.15)]{PSieve}. Take an orthonormal basis
of Maass cusp forms $f$ for $\Gamma_0(q)$ with weight
zero and trivial character. At a cusp $\mathfrak a$ use
\[
  f(\sigma_{\mathfrak a}(x+\ii y))
       =\sqrt y\sum_{n\ne0}\rho_{f,\mathfrak a}(n)
                 K_{\ii t_f}(2\pi |n|y)\e(nx),\qquad
             \lambda_f=\tfrac14+t_f^2 .
\]
The superscript $\exc$ restricts the sum to $0<\lambda_f<1/4$.
For these forms write
\[
         \theta_f=\sqrt{1/4-\lambda_f}\le\theta=\frac7{64}
\]
by Kim and Sarnak \cite[Appendix~2]{Kim}. For a coefficient
sequence $a$ on positive integers $n\asymp D$ put
\[
 \cL_q(X;a)=\sum_{f(q)}^{\exc} X^{2\theta_f}
             \left|\sum_n a(n)\rho_{f,\infty}(n)\right|^2 .
\]
We recall the following form of the exceptional large
sieve \cite[Lemma~2.10]{PascadiFractions}.

\begin{lem}\label{lem:comp}
Let $X\ge1$, $D\gg1$ and let $\Phi$ be a fixed nonnegative
smooth function with compact support in $(0,\infty)$ and
integral one. Then
\begin{align}
 \cL_q(X;a)
 &\pre (1+D/q)\norm{a}_2^2\notag\\
 &\quad+\left|\sum_{c\ge1}\frac1{cq}
       \sum_{m,n}a(m)\ov{a(n)} S(m,n;cq)
        \Phi\left(\frac{X\sqrt{mn}}{cq}\right)\right|.
                                              \label{eq:dual}
\end{align}
\end{lem}

In particular the sum in the second line is empty if
$XD/q$ is sufficiently small. For $X=1$ we can always
use $\cL_q(1;a)\pre(1+D/q)\norm a_2^2$ by the ordinary
spectral large sieve \cite[Lemma~H]{PSieve}. When using
\eqref{eq:dual} we can separate $\Phi$ by Fourier
inversion in $m/D,n/D$ after multiplication by smooth
cutoffs equal to one on the support. All these transforms
have a common rapidly decreasing majorant since
$c\asymp XD/q$. We shall sometimes take a single Fourier
transform in $\log(mn/D^2)$ instead.

The cusp $1/s$ with $s\mid q$ and $(s,q/s)=1$ will
also occur. For the indicated scaling, the sum of
squares at this cusp equals that at infinity. The
Atkin--Lehner operator is unitary and preserves each
eigenspace, as used in \cite[Corollary~4.5]{PascadiFractions}.
The equality also applies at negative indices upon
conjugation or reflection. We may choose a real basis
and use $\rho_{f,\mathfrak a}(-n)=\ov{\rho_{f,\mathfrak a}(n)}$.

%% file: amplification.tex
\section{Amplification on the two progressions}\label{sec:amplification}

We prove both estimates in Section~\ref{sec:fractions}.
Write $\frA$ for the case of Theorem~\ref{th:any}, and
$\fw,\fiI$ for the alternatives in Theorem~\ref{th:interval}.
In case $\frA$ normalize $\norm{\nu}_2^2=A$ by homogeneity,
omitting the zero sequence. In the other two cases we
have $\norm{\nu}_2^2\ll A$. Our goal for $\alpha\ne0$ is
\begin{equation}\label{eq:goal}
 \frac{|\cK|^2}{Y^2\norm{\alpha}_2^2 (Z/B)}
       \pre \frac{A}{T_0 L}(1+\cT)^{1/4},
                    \qquad \cT=\frac{|\vt| A}{L^2}.
\end{equation}
In cases $\fw,\fiI$ we have $\cT\pre 1/L$.

\subsect{The part of the denominator in the multiplier}
Separate $r=(n,\vt)$. Replace $n$ by $n/r$,
$\vt$ by $\vt/r$, $N,Z$ by $N/r,Z/r$ and $B$ by
$B/(r,B)$. Restrict $\alpha$ to $(m,r)=1$.
This preserves the phase and the remaining coprimality
condition is $(m,n/r)=1$ in the old variables.
The new step is still $\as T_0$, the ratio $Z/B$
can only decrease, and there are $\pre1$ choices
of $r$. We reuse all the letters. Henceforth
\begin{equation}\label{eq:post}
      (n,\vt)=1,\qquad
      Z\gg Y^{1/3},\quad Z\pre Y,\quad N\pre M\pre Y
\end{equation}
on the support, with $Y^{7/12}\pre Z$ in cases $\fw,\fiI$.
If $N\le Y^{2/3}$, Cauchy's inequality gives
\[
  |\cK|\ll A\sqrt{MN}\norm{\alpha}_2\sqrt{Z/B},
\]
which suffices since $A T_0 L\le L^2/4\ll Y^{1/3}$.
We may therefore suppose $N>Y^{2/3}$.

We can also suppose
\begin{equation}\label{eq:powerful}
                  n/\rad(n)\le T_0L.
\end{equation}
For completeness, as in \cite[Lemma~3.1]{PascadiFractions},
there are $\pre N/(T_0L)$ exceptional integers. Fix their
radical, at most $2N/(T_0L)$, and use the divisor bound
of Section~\ref{sec:analytic}. Apply Cauchy's inequality in
$m,n$ and complete in $x=\vt\ov m\bmod n$. The cost
squared is at most
\[
 \pre \norm{\alpha}_2^2 (Z/B)
      (1+M/N)\frac{N}{T_0L}(N+A)\norm{\nu}_2^2 .
\]
This follows from orthogonality in $x$, since $2A<N$.
It suffices for \eqref{eq:goal}.

\subsect{The first square}
We use the amplification of
\cite[Proposition~3.2]{PascadiFractions}. Here a single
integer $E=\lceil 1000\max(1,N/M)\rceil\pre1$ suffices.
Put $\cP=\{\ell\sim L:\ell\text{ prime},\ (\ell,C\vt)=1\}$.
For $m\sim M$ let $\cP_m$ omit the prime factors of $m$.
Then $|\cP_m|\gg L/\log L$ by the prime number theorem.
For each $m$ insert
\[
  1=\frac1{|\cP_m|}\sum_{\ell\in\cP_m}
          \ \sum_{v\bmod Em}\indc{n\ell\equiv v\bmod Em}.
\]
Apply Cauchy's inequality in $m,v$ and keep $C\mid m$
in the second factor. With a fixed nonnegative smooth
majorant $\Phi$ of $\ind_{[1,2]}$ supported on $[1/10,10]$,
\begin{align}
  |\cK|^2&\pre \frac{M\norm\alpha_2^2}{L^2}\msS_1,\label{eq:s1}\\
  \msS_1&=\sum_{C\mid m}\Phi(m/M)\sum_{v\bmod Em}
     \left|\sum_{\substack{\ell\in\cP,\ (m,\ell n)=1\\
                             n\sim N,\ n\ell\equiv v\bmod Em}}
               \beta_n\sum_a\nu_a\e_n(\vt a\ov m)\right|^2 .
                                                \notag
\end{align}
Use the two differences
$n_1\ell_1-n_2\ell_2$ and $a_1\ell_1-a_2\ell_2$ in
the expansion. The terms where at least one vanishes
contribute to $\msS_1$ at most
\begin{equation}\label{eq:D1}
 \pre L\norm{\beta}_2^2 A\left(\frac MC+\frac NB+
                 A\left(\frac{MA}{CN}+\sqrt{NL}\right)\right).
\end{equation}
In fact $2A<L$, so equality of $a_1\ell_1,a_2\ell_2$
implies equality of the indices and of the primes. When
both differences vanish we count $O(M/C)$ multiples.
When the first difference is nonzero it has only $\pre1$
divisors $m$ and $(\sum|\beta_n|)^2\ll (N/B)\norm\beta_2^2$.
When only the first difference vanishes put
$n_*=n_1\ell_1=n_2\ell_2$ and write $m=Cm'$. There is
no term unless $(C,n_*)=1$. The sum in $m'$ has phase
\[
          \e_{n_*}\big(\vt(a_1\ell_1-a_2\ell_2)
                                      \ov C\ov{m'}\big).
\]
Its gcd factor in \eqref{eq:complete} is $O(AL)$ by
\eqref{eq:post} and $(\ell_i,\vt)=1$. Sum over $a_1,a_2$
at cost $O(A^2)$ and use
$\sum_{n_*}(\sum_{n\ell=n_*}|\beta_n|)^2\pre L\norm{\beta}_2^2$.
This proves \eqref{eq:D1}.

The parenthesis is $\pre Y/T_0$ since
$A T_0\le L$, $A^2\le N$ and $L^6\ll Y$.
Thus \eqref{eq:D1} gives an admissible contribution
to \eqref{eq:goal}. Keeping only one of the conditions
$C\mid m$, $B\mid n$ at this stage would lose a factor
of size $T_0$ on one of the first two terms.

%% file: dispersion.tex
\section{The second square and the slope}\label{sec:dispersion}

In what remains of $\msS_1$ put
\[
  g=(n_1,n_2),\quad n_1=gu_1,\quad n_2=gg_2u_2,\qquad
                  g_2\mid g^\infty,\quad (u_2,g)=1 .
\]
Then $(u_1,g_2u_2)=1$. Both $B\mid g$ and $(C,g)=1$
hold. We have
\[
       0<\frac{|n_1\ell_1-n_2\ell_2|}{Em}<L
\]
on the support of $\Phi$. Since $(Em,\ell_1\ell_2)=1$,
neither prime divides the difference. Thus
$\ell_1\ne\ell_2$, $(g,\ell_1\ell_2)=1$ and
$(u_1\ell_1,g_2u_2\ell_2)=1$. Put
\begin{equation}\label{eq:d}
    w_1=u_1\ell_1-g_2u_2\ell_2,\qquad d=w_1/m .
\end{equation}
Since $(g,m)=1$, $d$ is a nonzero integer and $E\mid gd$.
Conversely for such a $d$ require
\begin{equation}\label{eq:divd}
        Cd\mid w_1,\qquad (w_1,gd)=|d| .
\end{equation}
These conditions give an integral $m=w_1/d$ divisible by $C$
and coprime to $g$. Its coprimality to $u_1u_2\ell_1\ell_2g_2$
then follows. The factor $\Phi$ imposes positivity.
Use dyadic blocks
\begin{equation}\label{eq:GD}
  g\asymp G,\quad g_2\asymp G_2,\quad |d|\asymp D,
  \qquad B\ll G,\quad GD\ll NL/M,\quad G_2\ll T_0L ,
\end{equation}
where the last bound follows from \eqref{eq:powerful}.
All dyadic sizes can be taken at least one, up to fixed
constants.

\subsect{The two phases}
Write $D'_1=a_1\ell_1-a_2\ell_2$ and $F=gg_2$.
The identity used in \cite[(3.13)]{PascadiFractions} is
\begin{align}
  a_1\frac{\ov m}{gu_1}-a_2\frac{\ov m}{F u_2}
    &\equiv -\frac{d a_1}{F u_1u_2\ell_2}
       +dD'_1\frac{\ov{u_1\ell_1 F}}{u_2\ell_2}
       +D'_1\frac{\ov{m u_2\ell_2}}{F}
                      \pmod 1.                         \label{eq:swap}
\end{align}
Take the common inverse of $m$ modulo $F u_1 u_2\ell_2$.
Substitute $g_2u_2\ell_2=u_1\ell_1-dm$. This leaves,
besides the first term, $D'_1\ov m/(F u_2\ell_2)$.
Split it by the Chinese remainder theorem and use
$m d\equiv u_1\ell_1\bmod u_2\ell_2$.

The first term on the right of \eqref{eq:swap} has
size $O(A/(MN))$. Dropping it in the exponential
costs $\pre L^2 A^3|\vt|\norm{\beta}_2^2/M$ in $\msS_1$.
Indeed $m$ divides a fixed nonzero difference, and
$(\sum|\nu_a|)^2\ll A^2$. The resulting cost in
\eqref{eq:goal} is $\pre A^3|\vt|/Y^2$, which suffices.

\subsect{Separation before Cauchy's inequality}
As in \cite[(3.20)--(3.24)]{PascadiFractions}, separate
$\Phi(w_1/(dM))$ without a loss when $D$ is small.
For clarity put
\[
     \lambda=\frac{N L|d|}{g g_2 u_2\ell_1 D},\qquad
     v=\frac{N L}{g D M}.
\]
The weight is the integral over $\xi\in\R$ of
\[
   \lambda\,\widehat\Phi(\xi\lambda)
             \e\left(\xi v\left(\frac{u_1}{g_2u_2}
                                   -\frac{\ell_2}{\ell_1}\right)\right)
\]
for positive $d$. For negative $d$ replace $\widehat\Phi(\xi\lambda)$
by $\widehat\Phi(-\xi\lambda)$. Since $\lambda\asymp1$,
truncate at $|\xi|\le Y^\eps$ with error smaller than
any power of $Y^{-1}$. Express the transform by its
defining integral, with argument of $\Phi$ now
$t g g_2u_2/N$. This gives the two factors
\[
  \Phi(t g g_2u_2/N)\e(\xi v u_1/(g_2u_2)),\qquad
  \frac{L|d|}{\ell_1 D}
             \e(-\xi v\ell_2/\ell_1-t\xi Ld/(\ell_1 D)).
\]
Here $t$ ranges over a fixed compact interval. The first
factor may be placed with the $\beta$'s. Denote the
second by $\gamma_{\ell_1,\ell_2,d,g}$, setting it to
zero unless $E\mid gd$ and $g|d|<EL$. Both conditions
hold on the original support. The factor is bounded
independently of the integration parameters. After
this separation no further size or sign restriction on
$w_1/d$ is imposed.

Partition the ordered pairs of distinct primes by the
first binary digit where they differ and the value there
on the first prime, using equal lengths with initial zeros.
There are $O(\log L)$ classes. The two projections of
each class are disjoint, which is the property used in
\cite[Lemma~2.8 and Proposition~3.5]{PascadiFractions}.
For a fixed class, separate the last phase in
\eqref{eq:swap} by summing in the residue
\[
                v_0\equiv D'_1\ov{m\ell_2}\pmod F .
\]
Take absolute values inside this residue sum and apply
Cauchy's inequality over $g,g_2,u_1,u_2,v_0$.

The first squared norm in this application is
\begin{align}
 \sum_{g,g_2}gg_2\sum_{u_1,u_2}
       |\beta_{gu_1}\beta_{gg_2u_2}|^2
  &\pre \sum_{\substack{g\asymp G\\B\mid g}}\frac{Z^2}{g}
   \ll B(Z/B)^2.                                      \label{eq:betanorm}
\end{align}
Indeed $gg_2\pre L^2T_0\pre Z$ in both parts of
\eqref{eq:post}, by $T_0^2\pre L$ and $T_0=1$ in
case $\frA$. There are $\pre1$ choices of $g_2$ per $g$.

Denote the other squared norm by $\msS_4$.
Its outer sum is over the same variables, retaining
$B\mid g$, $(g,C\vt)=1$, $g_2\mid g^\infty$ and the
coprimalities in $u_1,u_2,g,g_2$. We drop the support
conditions $(u_1u_2,\vt)=1$ in this squared norm.
In place of the supports
of $\beta$ we insert the majorant
$\Phi(u_1G/N)\Phi(u_2GG_2/N)$, enlarging the fixed
support and plateau by absolute factors if needed.
The inner sum to be squared in modulus is
\[
  \sum_{\ell_1,\ell_2,d,a_1,a_2}
     \gamma_{\ell_1,\ell_2,d,g}\nu_{a_1}\ov{\nu_{a_2}}
             \e_{u_2\ell_2}(\vt d D'_1\ov{u_1\ell_1 F})
\]
with \eqref{eq:divd}, the condition on $v_0$, the prime
class and the above coprimalities. In particular every
term before expansion has $w_1\ne0$, even with the new
support, since $(u_1\ell_1,g_2u_2\ell_2)=1$ and both
factors exceed one. Equations~\eqref{eq:s1} and
\eqref{eq:betanorm} show that the contribution remaining
in \eqref{eq:goal} is at most
\begin{equation}\label{eq:before4}
          \pre\frac{\sqrt B}{Y L^2}\sup\sqrt{\msS_4}.
\end{equation}
Here and below the supremum is over the blocks and the
separation parameters. We use that $\eps$ in the
truncation can be arbitrarily small.

\subsect{Expanding the square}
Use $\ell_3,\ell_4,d',a_3,a_4,m'$ for the conjugate
copy and put $D'_2=a_3\ell_3-a_4\ell_4$,
$w_2=u_1\ell_3-g_2u_2\ell_4$. Define
\begin{gather}
 d_0=(d,d'),\qquad \delta=d/d_0,\qquad \delta'=d'/d_0,\qquad
 b=d_0|\delta\delta'|,\qquad P=\prod_{j=1}^4\ell_j,\label{eq:b}\\
 B_1=\delta\ell_3\ell_4 D'_1-\delta'\ell_1\ell_2 D'_2,\qquad
 B_2=\delta\ell_4^2 D'_1-\delta'\ell_2^2 D'_2 .        \label{eq:B1}
\end{gather}
We have
\begin{equation}\label{eq:cross}
     (P,bgC\vt)=1,\qquad (b,g_2u_1u_2)=1,\qquad
                        (u_1\ell_1\ell_3,u_2\ell_2\ell_4)=1 .
\end{equation}
For the first claim, $g|d|/E$ denotes $g$ times
$|d|$ divided by $E$. This is an integer less than $L$
by the restrictions on $\gamma$, and the same holds
for $d'$. No prime from the amplifier divides $E$. For the
second claim use $d\mid w_1$, $d'\mid w_2$ with the
coprimalities in each copy. The last uses disjointness
of the prime projections.

\subsect{The diagonal $B_1=0$}
Here the two fractions
\[
  \frac{dD'_1}{\ell_1\ell_2},\qquad
  \frac{d'D'_2}{\ell_3\ell_4}
\]
are equal and in lowest terms, since all $a_i$ are
positive and smaller than each prime. The pairs are
equal in order. For fixed common fraction the number
of choices in either copy is $\pre1$. Its nonzero
numerator specifies $d$ up to a divisor choice, then
reduction modulo the two primes determines both indices.
Use Cauchy's inequality within this fibre for fixed
$g,g_2,u_1,u_2,v_0$. After this step one copy determines
$v_0$. For fixed $u_2,\ell_1,\ell_2$ there are
$O(N/(GC))$ choices of $u_1$ by $C\mid w_1$.
Then $d\mid w_1\ne0$. Counting $O(G/B)$ choices of
$g$ gives the diagonal bound in $\msS_4$
\begin{equation}\label{eq:D4}
                \pre \frac{N^2 L^2 A^2}{B C G G_2}.
\end{equation}
Its contribution in \eqref{eq:before4} is
$\pre A/(T_0 L)$ since $G\gg B$.

\subsect{The nonzero difference}
Consider $B_1\ne0$. The sum over $v_0$ gives
$D'_1m'\ell_4\equiv D'_2 m\ell_2\bmod F$.
Both terms are also multiples of $C$, and $(C,F)=1$.
Multiplication by $d_0\delta\delta'$ gives exactly
\begin{equation}\label{eq:prez}
                u_1 B_1\equiv g_2u_2 B_2\pmod{C b F}.
\end{equation}
It follows that $g_2\mid B_1$. Put
\[
      g_1=(B_1/g_2,g),\qquad g=g_0g_1,\qquad
      \Delta=B_1/(g_1g_2).
\]
Then $g_1\mid B_2$ and $(\Delta,g_0)=1$. The phase
after combining the two copies is
\begin{equation}\label{eq:phase4}
         \e_{u_2\ell_2\ell_4}
             \left(\vt d_0\Delta\ov{u_1\ell_1\ell_3g_0}\right).
\end{equation}
By \eqref{eq:divd}, $(C,u_2)=1$. By \eqref{eq:cross}
we may therefore take $z=u_1\ov{u_2}\bmod C b g$.
The two divisibilities and two gcd conditions from
\eqref{eq:divd} become
\begin{align}
  z\ell_1&\equiv g_2\ell_2\pmod {Cd},&
            (z\ell_1-g_2\ell_2,gd)&=|d|,\notag\\
  z\ell_3&\equiv g_2\ell_4\pmod {Cd'},&
            (z\ell_3-g_2\ell_4,gd')&=|d'| .          \label{eq:slope}
\end{align}
With these conditions we must retain on the four indices
\begin{equation}\label{eq:index}
 \begin{gathered}
   g_1g_2\mid B_1,\quad \Delta=B_1/(g_1g_2)\ne0,\quad
      (\Delta,g_0)=1,\quad g_1\mid B_2,\\
                 z\Delta\equiv B_2/g_1\pmod {C b g_0}.
 \end{gathered}
\end{equation}
Conversely, \eqref{eq:slope} and \eqref{eq:index}
imply \eqref{eq:divd} in both copies and
\eqref{eq:prez}, hence the original congruence in $v_0$.

Two counts will be used repeatedly. First, the
congruences in \eqref{eq:slope} fix $z$ modulo $C b$
and force
\begin{equation}\label{eq:primecong}
               C d_0\mid\ell_1\ell_4-\ell_2\ell_3
\end{equation}
by $(C d_0,g_2)=1$. There are at most $g$ lifts.
Second, for fixed indices there are at most $g_1$
lifts by \eqref{eq:index}. Indeed, writing $z=z_0+C b v$,
one determines $v$ modulo $g_0$ after division by $C b$,
as in \cite[Lemma~3.6]{PascadiFractions}. This last
count uses the full modulus. For instance, if
$Cb=g_0=3$, $g_1=1$, $z_0=\Delta=B_2/g_1=1$, the
congruence reduced modulo $g_0$ alone would allow
$1,4,7\bmod9$, where the full congruence allows only $1$.
This illustrates the lifting step in the coefficient
count of \cite[\S3]{Arzeno}.

%% file: completion.tex
\section{Completion with all four indices}\label{sec:completion}

Introduce dyadic blocks $g_i\asymp G_i$ for $i=0,1$,
$d_0\asymp D_0$. Use $G=G_0G_1$ up to absolute factors
and set
\[
  U=D/D_0,\quad |\delta|,|\delta'|\asymp U,\qquad
  F_0=G G_2,\qquad p=\frac L{GD}.
\]
In particular $1\ll U$, $1\pre p$ by \eqref{eq:GD}.
The parameters for completion and for Kuznetsov are
\begin{align}
  s&=\ell_2\ell_4,\qquad q=C b g g_0 P,\qquad r_*=q/s,
      \qquad t=P g_0 z\ov s\bmod q,\notag\\
  Q_*&=C G G_0 D^2 L^4/D_0,\qquad S=L^2,\qquad R=Q_*/S,
     \qquad C_*=\frac{N}{G G_2},\label{eq:params}\\
  H_*&=\frac{C G D^2 L^2}{D_0G_2},\qquad
  K_*=\frac{|\vt| A D L^3}{G_1G_2} .\notag
\end{align}
Here the inverse of $s$ in $t$ is modulo $C b g$.
We have $(s,r_*)=1$, $s\asymp S$, $r_*\asymp R$ and
$q\asymp Q_*$. The product $P$ includes multiplicities.

\subsect{Tuples and coefficients}
Let $\omega$ stand for
\[
     (g_0,g_1,g_2,d_0,\delta,\delta',\ell_1,\ell_2,\ell_3,\ell_4,z).
\]
We retain the conditions already imposed on these
parameters, including $(z,bg_2)=1$,
\eqref{eq:slope} and the dyadic conditions. The
coefficients below use \emph{all} quadruples
$\ba=(a_1,a_2,a_3,a_4)$ satisfying \eqref{eq:index}.
Fix a sign $\sigma=\pm1$ and put
\[
   a_\omega(k)=
      \sum_{\substack{\ba\ \mathrm{satisfying}\ \eqref{eq:index}\\
                              \sigma\vt d_0\Delta=k}}
        \nu_{a_1}\ov{\nu_{a_2}\nu_{a_3}}\nu_{a_4},
       \qquad k>0.
\]
We have $k\ll K_*$. Let $\psi,\chi$ be fixed smooth dyadic
cutoffs supported in $[1/2,2]$, and put $a_\omega^K(k)
=\psi(k/K)a_\omega(k)$. They may be chosen from a smooth
partition on the positive integers including the index $1$.
For lengths $K\ll K_*$ and $H\pre H_*$, both $\gg1$,
consider
\begin{align}
 \cB_\omega={}&\sum_k a_\omega^K(k)
   \sum_{h>0}\chi(h/H)\e_q(\epsilon_1 ht)\notag\\
   &\hspace{7mm}\cdot\sum_{(c,r_*)=1}
       \frac{\Psi_\omega(h/H,c/C_*)}{c}
               S(k\ov{r_*},\sigma\epsilon_1 h;sc),
                 \qquad \epsilon_1=\pm1.               \label{eq:bilinear}
\end{align}
The weights $\Psi_\omega$ are smooth with uniform derivative
bounds on a fixed compact subset of $(0,\infty)^2$.
All signs are fixed in a block. Write
\begin{equation}\label{eq:F}
          \cF=\frac{B D_0}{C G^2 D^2}
                              \sum_\omega|\cB_\omega|.
\end{equation}

\begin{prop}\label{prop:red}
It suffices for \eqref{eq:goal} to prove uniformly
\begin{equation}\label{eq:Fgoal}
      \cF\pre \frac{Y A^2 L^4}{T_0^2}(1+\cT)^{1/2}.
\end{equation}
\end{prop}

\begin{proof}
After opening the square, keep the four indices together
as in \cite[\S3]{Arzeno}. Indeed the factors $\gamma$
and the original prime class are independent of them.
For fixed $\omega$ the variable $c=u_2$ satisfies
$(c,r_*)=1$. The conditions in $u_1$ are
\[
                 u_1\equiv z c\pmod{C b g},\qquad (u_1,sc)=1 .
\]
These recover all the coprimalities in
\eqref{eq:cross} and $(u_1,g_2)=1$, given the tuple
conditions and $(c,r_*)=1$. Apply \eqref{eq:poisson}
with progression modulus $C b g$ and inverse modulus
$sc$ to \eqref{eq:phase4}. The external factor is
$N/(G C b g s c)$. The additive phase is
$\e_{C b g}(h z\ov s)$ as $c$ cancels. The first entry
in the Kloosterman sum is
\[
   \vt d_0\Delta\ov{\ell_1\ell_3 g_0 C b g}
                        \equiv \sigma k\ov{r_*}\pmod{sc}.
\]
Changing both signs of a Kloosterman sum preserves it.
The new weight contains
\[
        \Phi(c/C_*)\widehat\Phi\left(\frac{hN}{G C b g s c}\right).
\]
It meets the derivative bounds above, even on large
dyads, by rapid decrease. We can truncate smoothly at
$Y^\eps H_*$ with negligible error, where the implicit
power losses tend to zero with $\eps$. All bounds
below apply to these slightly extended ranges with
the corresponding $Y^{O(\eps)}$ loss. Hence for
$h\ne0$, after dyadic subdivision and absolute values
in $\omega$, we obtain at most
\begin{equation}\label{eq:six}
               \pre \frac{N D_0}{C G^2 D^2 L^2}
                            \sup\sum_\omega|\cB_\omega|
\end{equation}
in $\msS_4$. This is the step where a triangle inequality
in the four indices separately would change the argument.

For $h=0$ a short estimate suffices. For fixed
$\omega,\ba$ the Ramanujan bound gives
\[
  \sum_{c\asymp C_*}\frac{(k,sc)}{c}
           \ll L^2\sum_{c\asymp C_*}\frac{(k,c)}c\pre L^2 .
\]
There are $\pre G^2 L^4 D^2/D_0$ choices of $\omega$,
using $O(G)$ slopes, and the sum of the absolute
weights in $\ba$ is $O(A^4)$. Thus the cost in
$\msS_4$ is $\pre N L^4 A^4/C$. In \eqref{eq:before4}
this gives $\pre A^2/\sqrt Y$, which suffices since
$A T_0 L\le L^2/4$. The nonzero terms give
$\pre\sqrt N\sup\sqrt{\cF}/(Y L^3)$ by \eqref{eq:six}.
This proves the proposition.
\end{proof}

We will use
\begin{equation}\label{eq:small}
       H_*\ll Q_*,\qquad K_* H_*\pre R S^2 C_*^2 .
\end{equation}
Indeed $H_*/Q_*=1/(G_0G_2L^2)$ and
$K_*H_* /(R S^2 C_*^2)=|\vt|A GD/(L N^2)$.
The latter is small even in case $\frA$.

%% file: spectral.tex
\section{Two spectral inequalities to be proved}\label{sec:spectral}

\subsect{Counting the tuples}
Let $i$ count the equalities $\ell_1=\ell_3$,
$\ell_2=\ell_4$. There are no other possible prime
coincidences. Set
\[
 L_i=L^{4-i},\quad C_0=C_1=C,\quad C_2=1,\quad
 \mathfrak m_0=1,\quad \mathfrak m_1=1+A/U,\quad
                          \mathfrak m_2=A^2 .
\]
Here the index in $C_i$ is local to the proof of the
fraction estimates. Split $B=B_0 B_1^*$ with
$B_0\mid g_0$, $B_1^*\mid g_1$, using for example
$B_0=(g_0,B)$. The superscript distinguishes $B_1^*$
from the form in \eqref{eq:B1}. Define
\begin{equation}\label{eq:masses}
  \Omega_i=\frac{G^2 D^2 L_i}{D_0 B C_i},\qquad
  E_i=\frac{G D^2 L_i A^4}{D_0 B_0 C_i}.
\end{equation}
All estimates will be applied separately for each
choice of $i,B_0,B_1^*$, and remain true for subfamilies
of the tuples. We shall also use, in specified cases,
a partition into dyadic blocks
\begin{equation}\label{eq:f}
             f_*=(b,g_0B_1^*)\asymp F_* .
\end{equation}
The unpartitioned bounds below have the same form
with $F_*$ replaced by $1$.

\begin{lem}\label{lem:norms}
For each block and either sign $\sigma$ one has
\begin{equation}\label{eq:norms}
    \#\{\omega\}\pre\Omega_i/F_*,\qquad
    \sum_\omega\norm{a_\omega^K}_2^2\pre E_i\mathfrak m_i/F_* .
\end{equation}
In cases $\fw,\fiI$ with $i=0$ we can insert the further factor
$1/\min(V,A)$ in the second bound, where
$V=\max(1,K_*/K)$. Under the same assumptions
we can alternatively insert $1/B_1^*$ there.
\end{lem}

\begin{proof}
For fixed $g_0$ there are $\pre1$ possible $f_*$.
Distribute its prime powers, allowing splits, between
$d_0,\delta,\delta'$. The count of these three variables
is $\pre D_0U^2/F_*$ by counting multiples in each
interval. For $i<2$, fix all but one nonrepeated prime
and determine that prime modulo $C$ by \eqref{eq:primecong}.
This gives $O(L_i/C_i)$ lists since $C\pre\sqrt L$.
For $i=2$ we count them all. The number of choices of
$g_0,g_1,g_2$ is $\pre G/B$ and there are at most $g$
slopes. This proves the first assertion.

For the norm, count collisions as in \cite[\S3]{Arzeno}.
At a given $k$ two quadruples give the same $B_1$.
If all primes differ, reduction modulo each determines
one index, using \eqref{eq:cross} and $2A<L$.
If only $\ell_1=\ell_3$, divide by that prime before
reducing modulo $\ell_2,\ell_4$. This fixes $a_1,a_3$.
For the differences $x_j$ of the other indices one
has $\delta x_2=\delta' x_4$. This gives
$O(1+A/U)$ possibilities, and likewise for the other
single coincidence. With both equalities, after division
by $\ell_1\ell_2$ we have
$\delta D'_1-\delta'D'_2$ fixed. Fix $a_3,a_4$,
then $a_1,a_2$ are determined. Thus Cauchy's inequality
in a fibre costs $O(\mathfrak m_i)$.

Count $g_0$ in $\ll G_0/B_0$ ways. For fixed $g_0$,
primes and $d_0,\delta,\delta'$, the sum of squared
weights on the quadruples is $\ll A^4$. Once $B_1\ne0$
is fixed by the quadruple there are $\pre1$ choices
of $g_1,g_2$ and $O(G_1)$ choices of $z$ by the
full congruence in \eqref{eq:index}. This proves
\eqref{eq:norms}.

For $i=0$, the support of $k$ restricts one index to
an interval of length $O(A/V)$ when the other three
are fixed. This follows by dividing the restriction
$|B_1|\ll G_1G_2 K/(D_0|\vt|)$ by a coefficient of
size $\asymp U L^3$. For weights bounded by one it
gives the claimed saving. For general $\nu$ it is
\emph{only the unrefined estimate} in \eqref{eq:norms}
that we use. Finally $B_1^*\mid B_1$ is a primitive
linear condition modulo $B_1^*$. At each prime divisor
of $B_1^*$, all $\ell_j$ are units and at least one of
$\delta,\delta'$ is a unit. Thus there are $(B_1^*)^3$
solutions modulo $B_1^*$. With $B_1^*\pre A$ this
gives $\pre A^4/B_1^*$ quadruples.
\end{proof}

\subsect{From the bilinear sum to two sums of squares}
For common real parameters $\xi,\eta$ put
\[
  a_{\omega,\xi}(k)=a_\omega^K(k)\e(\xi k/K),\qquad
  b_{\omega,\eta}(h)=\chi(h/H)\e_q(\epsilon_1 ht)\e(\eta h/H).
\]
Choose $X_1,X_2\ge1$ constant on a block. Suppose for
some fixed $a\ge0$ we have
\begin{align}
  \sum_\omega\cL_q(X_1;a_{\omega,\xi})
       &\pre (1+|\xi|)^a E_i P_1,\label{eq:first}\\
  \sum_\omega\cL_q(X_2;b_{\omega,\eta})
       &\pre (1+|\eta|)^a H\Omega_i P_2 .\label{eq:second}
\end{align}
These estimates are to hold also with conjugations of the
weights and changes of signs of the phases, as needed
below. Write
\[
                  J=\frac{K X_1}{Q_*},\qquad P_{\rm reg}=1+K/Q_* .
\]

\begin{prop}\label{prop:trace}
Under \eqref{eq:first} and \eqref{eq:second},
\begin{equation}\label{eq:trace}
 \sum_\omega|\cB_\omega|\pre
 S\sqrt{R H E_i\Omega_i}
 \left(\sqrt{P_{\rm reg}\mathfrak m_i}
    +\sqrt{P_1P_2}
            \max\left(1,\frac{S C_*^2}{H X_2 J}\right)^\theta\right).
\end{equation}
\end{prop}

\begin{proof}
We detail the reduction to make explicit the common
parameters of integration. We follow
\cite[Corollary~16]{PSieve}, the two large sieves in
\cite{Arzeno} and the separation over levels in
\cite{Pouly2026Levels}. By \cite[Lemma~B]{PSieve},
the generalized modulus between $\infty$ and $1/s$
is $sc\sqrt{r_*}$ for $(c,r_*)=1$. The sum in
\eqref{eq:bilinear} is the Kloosterman sum for these
cusps. Both cusp parameters in the large sieve are
$1/q$. Extract $s\sqrt{r_*}$ to put the reciprocal
modulus in the trace formula.

Set $X=s C_*\sqrt{r_*}/\sqrt{KH}$ and
$y=X\sqrt{kh}/(sc\sqrt{r_*})$. In the smooth weight
replace $c/C_*$ by $\sqrt{(k/K)(h/H)}/y$.
Multiply by fixed auxiliary cutoffs in $k/K,h/H$
equal to one where required. Fourier invert in these
two variables with $y$ held fixed. The transform and
all its derivatives in $y$ are bounded by
$O_D((1+|\xi|+|\eta|)^{-D})$ for each fixed $D$,
and $y$ ranges over a fixed compact subset of
$(0,\infty)$. In particular these majorants hold
independently of $\omega$. Keep the integrations
outside the sums of absolute values.

Apply Kuznetsov, in the form of \cite[Proposition~E,
Lemma~D and Lemma~H]{PSieve}. By \eqref{eq:small}
we may take $X\gg1$ for the effective terms after
a sufficiently small truncation loss. At dyadic
tempered height $T'\ge2$ the transforms are
$\pre (T')^{-5/2}$ after extraction of the rapid
decay in $\xi,\eta$, and $\pre1$ at bounded height.
The same estimates apply in the continuous and
holomorphic terms with their respective parameters.
By Cauchy's inequality the product of the two norms
there for a fixed tuple is at most
\[
 \pre\sqrt{((T')^2+K/q)((T')^2+H/q)}
                     \norm{a_\omega^K}_2\sqrt H .
\]
This is summable against the transform bounds. Use
\eqref{eq:norms}, $H\pre Q_*$ and Cauchy's inequality
in $\omega$ to obtain the first term of \eqref{eq:trace}.

For each exceptional form the transform is
$\ll(1+\log(2+X))X^{2\theta_f}$ apart from Fourier decay.
This estimate is uniform as $\theta_f$ tends to zero.
For equal signs it follows by differentiating
$J_{\pm 2\theta_f}(u)$ in the order in their difference,
using the power series for $u\asymp1/X$. For opposite
signs integrate $\exp(-u\cosh v)\cosh(2\theta_f v)$
over $v\ge0$, splitting at $\max(1,\log(2/u))$.
Now
\[
   X^{2\theta_f}\asymp (X_1 X_2)^{\theta_f}
                   \left(\frac{S C_*^2}{H X_2 J}\right)^{\theta_f}.
\]
Bound the last factor by the maximum in
\eqref{eq:trace} raised to $\theta$. Even when the
quotient is small, the weights in the two large sieves
are still needed. Apply
Cauchy's inequality jointly to the tuples and forms at
fixed $\xi,\eta$, transport the second cusp to infinity,
and use \eqref{eq:first} and \eqref{eq:second}. Integrate
with $D$ sufficiently large. This gives the second term.
\end{proof}

%% file: arcs.tex
\section{Four short intervals for a unit and four for its inverse}\label{sec:arcs}

We isolate an elementary estimate for the first large
sieve. The four coordinates will occur in pairs. In
each pair the two coordinates have a common congruence.
Two further congruences can link the first pair to the
second. We keep their moduli in the count.

Let $u,v,C',F,d_*$ be positive integers, $(u,v)=1$,
$u,v\asymp U$, and $T'\ne0$ an integer. Put
\[
 m=C'uv,\quad h_u=(T',C'u),\quad h_v=(T',C'v),\quad
 h=(T',m).
\]
Put $B'=d_*L/A$, $W'=C'UFB'$ with $1\le A\le L$. Sum over ordered lists of four
pairwise coprime integers $\ell_j\sim L$ with product
$P$ prime to $T'uv$. Put
\[
 u_1'=u_2'=u,\quad u_3'=u_4'=v,\quad b_j=C'u_j'\ell_j.
\]
Let $V'\ge1$ and assign to an integer vector $\mathbf X$
of length four the weight
\[
  w(\mathbf X)=\sup_{|s|\le V'W'}
           \prod_{j=1}^4(1+|X_j+s|/W')^{-1}.
\]
We sum only over vectors with entries
$\ll (V'+A)W'$, with a fixed implied constant.

\begin{lem}\label{lem:arcs}
Sum $w(\mathbf X)w(\mathbf Y)$ over the lists above,
units $x\bmod mP$, $y=\ov x\bmod mP$, and vectors
$\mathbf X,\mathbf Y$ satisfying
\begin{align}
  X_j&\equiv T'x,\quad Y_j\equiv T'y\pmod{b_j}
                                        &&(1\le j\le4),\notag\\
  X_j&\equiv X_{j+1},\quad Y_j\equiv Y_{j+1}
                   \pmod{C'u_j'F} &&(j=1,3).           \label{eq:link}
\end{align}
When $X_jY_j\ne(T')^2$ for all $j$, let $D'\mid U'\mid F$
be positive integers and impose also
\begin{equation}\label{eq:extra}
 C'D'\mid X_1-X_3,\quad
 C'U'\mid Y_1-Y_3+\omega_0(X_1-X_3)
\end{equation}
where $\omega_0$ is any integer depending only on
$x\bmod m$. The sum in this case is
\begin{equation}\label{eq:arcs}
             \pre (V')^2m F^4(B')^8/(D'U').
\end{equation}
When at least one product equals $(T')^2$, even
without \eqref{eq:extra} the sum is
\begin{equation}\label{eq:exactarcs}
           \pre (vh_u+uh_v)L^2 F^2(B')^4+hL^4
                         +m F^2(B')^8 .
\end{equation}
There is no requirement that $(C',P)=1$.
\end{lem}

\begin{proof}
Choose shifts attaining the suprema. Split into dyadic
classes with
\[
  1+|X_j+s|/W'\asymp R_j,\qquad
  1+|Y_j+s'|/W'\asymp S_j,\qquad R_j,S_j\ge1 .
\]
The cost of the weights is $O(\prod_j(R_jS_j)^{-1})$.
Thus we may allow these eight dyadic factors in our counts.
We have
\begin{equation}\label{eq:xy}
                         b_j\mid X_jY_j-(T')^2 .
\end{equation}
Whenever this difference is nonzero there are $\pre1$
choices of $\ell_j$ once the integers are fixed.

Cut the two shift intervals into pieces of length
$W'$. Once the pieces have been chosen we have fixed
intervals for all eight integers, independently of
$\bl$. Fix also $x_0=x\bmod m$, which fixes $y\bmod m$.
Each $X_j,Y_j$ is fixed modulo $C'u_j'$. Thus in one
pair we have
\[
   O(F^2(B')^2 R_j S_j),\qquad
   O((B')^2 R_{j+1} S_{j+1})
\]
successive choices of $(X_j,Y_j)$ and $(X_{j+1},Y_{j+1})$.
The second bound uses \eqref{eq:link}. Either order is
allowed. With all eight integers and the $\ell_j$ fixed,
write $x=x_0+mk$. Then
\[
     T'\frac{uv}{u_j'}k\equiv
                \frac{X_j-T'x_0}{C'u_j'}\pmod{\ell_j}.
\]
The multiplier is a unit. Thus $k\bmod P$ is fixed.
This step also explains why $C'$ may share prime
factors with $P$.

If none of the four products equals $(T')^2$, count
$O((V')^2)$ pairs of pieces and at most $m$ choices
of $x_0$. Choose $X_1,X_3$ first. Write them as
$T'x_0+C'u n_1,T'x_0+C'v n_3$. The first test of
\eqref{eq:extra} imposes $un_1-vn_3\equiv0\bmod D'$.
A square of side $D'$ contains $D'$ such pairs of
residues since $(u,v)=1$. Covering by complete squares
gives the gain $1/D'$ as the two length bounds
$FB'R_j$ are at least $D'$. With $X_1,X_3$ fixed the
second test gives $1/U'$ in the same way for
$Y_1,Y_3$. Count the partners as before. This proves
\eqref{eq:arcs}.

If at least one product equals $(T')^2$, choose the two
integers of such an equality first by factorization,
in $\pre1$ ways. This leaves $O(R_j S_j)$ possible
pairs of shift pieces, already paid for by the weights.
Each equality costs $O(L)$ choices of $\ell_j$ with no
further cost for the integers. A pair with at least one
equality therefore costs $\pre L^2+L(B')^2$, apart from
the dyadic factors. For a single equality in that pair
use the step $C'u_j'F$ on its partner.

An equality in the first pair fixes $T'x_0\bmod C'u$,
leaving at most $vh_u$ choices. In the other pair the
bound is $uh_v$. Equalities in both leave at most $h$
choices by $(u,v)=1$. Hence the remaining cost is
\[
   \pre (vh_u+uh_v)(L^2+L(B')^2) F^2(B')^4
                         +h(L^2+L(B')^2)^2 .
\]
When $(B')^2\le L$ the first two terms of
\eqref{eq:exactarcs} suffice. Otherwise use
$vh_u,uh_v,h\le m$ and $L\le (B')^2$. Summing
the dyads completes the proof.
\end{proof}

%% file: first.tex
\section{The first large sieve for bounded weights}\label{sec:first}

We prove \eqref{eq:first} for the four distinct primes
in Theorem~\ref{th:interval}. Throughout this section
$i=0$. We have
\begin{equation}\label{eq:kq}
    \frac{K}{Q_*}\ll \frac{\cT D_0p}{C G G_2 V},
         \qquad V=\max(1,K_*/K).
\end{equation}
The right side is $\pre1$ because $D_0p\ll L/G$ and
$|\vt|A\pre L$. For $X_1=\max(1,c_1Q_*/K)$ with a
sufficiently small fixed $c_1>0$, we have $J\gg1$,
and \eqref{eq:norms} multiplied by $P_{\rm reg}$ is
available on the first side. We call this the basic
choice. It follows from Lemma~\ref{lem:comp} with an
empty sum, or from the ordinary large sieve if $X_1=1$.

\subsect{A primitive linear form}
Write
\[
  \ba_*=(\delta\ell_3\ell_4,-\delta'\ell_1\ell_2),\qquad
  \mathbf b_*=(\delta\ell_4^2,-\delta'\ell_2^2).
\]
These are the coefficient rows of $B_1,B_2$ in $D'_1,D'_2$.
Fix the class $z_0\bmod C b$ prescribed by
\eqref{eq:slope} and write $z=z_0+C b n$, $n\bmod g$.
The row
\begin{equation}\label{eq:intform}
  \bl_n=\frac{z\ba_*-g_2\mathbf b_*}{C b}
        =\bl_0+n\ba_*
\end{equation}
is integral and each entry is a unit modulo $F=gg_2$
for each allowed slope. Indeed the first entry is up
to sign $\ell_4(z\ell_3-g_2\ell_4)/(Cd')$. Use
\eqref{eq:slope} and $g_2\mid g^\infty$. The other
entry uses the first line of \eqref{eq:slope}.
Consequently, apart from the sign and nonvanishing
of the frequency, \eqref{eq:index} amounts to
\begin{equation}\label{eq:tests}
   g_1g_2\mid B_1,\qquad (B_1/(g_1g_2),g_0)=1,\qquad
                         F\mid \bl_n\cdot(D'_1,D'_2).
\end{equation}
In fact the first and last conditions imply $g_1\mid B_2$.

\subsect{Using Weil's bound}
\begin{prop}\label{prop:W}
In case $\fw$ we can take
\begin{equation}\label{eq:JW}
       J\gg J_{\fw}=\frac{Q_* B^2}{D_0G_1 A^8 F_*^2},\qquad
       P_1\pre\frac1{F_* B_1^*}
\end{equation}
in \eqref{eq:first}.
\end{prop}

\begin{proof}
Use the basic choice if $J_{\fw}\le1$ or $K/Q_*\ge J_{\fw}$.
Otherwise take $X_1=J_{\fw} Q_*/K$. The norm term
has the desired bound by Lemma~\ref{lem:norms}.
For each pair $k,k'$ the Weil bound in \eqref{eq:dual}
and summation over $c\asymp J$ cost
\[
  \pre\sqrt{J/Q_*}\,(k,q)^{1/2}.
\]
Indeed $(k,k',cq)\le(k,q)(k,c)$ and
$\sum_{c\asymp J}(k,c)\pre J$. We have
\begin{equation}\label{eq:kgcd}
   (k,q)\pre D_0 G_1(C,B_1)
                (\delta,\vt D'_2)(\delta',\vt D'_1).
\end{equation}
To see this, cancel $d_0$ and use $(g,\vt)=1$,
$(g_0,\Delta)=1$, $(C,\vt)\pre1$. The product
$P$ is prime to $\vt B_1$, as is seen by reducing
\eqref{eq:B1} modulo each distinct prime. Finally
$(C,\Delta)\le(C,B_1)$ and the two gcd's with
$\delta,\delta'$ follow from \eqref{eq:B1}, since
$(\delta,\delta')=1$.

Fix $g_0$, the four primes and $d_0$. For fixed
$\delta,\delta',\ba$ with $B_1\ne0$, count $g_1,g_2$
in $\pre1$ ways and $z$ in $O(G_1)$ ways. For $k'$ we use an extra condition. Put
\[
      E'=(B_1^*,\ell_1\ell_4-\ell_2\ell_3),\qquad h_0=B_1^*/E'.
\]
Since $B_1^*\mid B_1,B_2$, linear combinations give
$h_0\mid\delta D'_1$ and $h_0\mid\delta'D'_2$.
By \eqref{eq:tests} the two differences are unit
multiples of one another modulo $h_0$. Thus $h_0$
divides both, as $(\delta,\delta')=1$. Choose $a_3,a_4$
in this second copy using $h_0\mid D'_2$, then $a_1,a_2$
using the last condition of \eqref{eq:tests} modulo $B$.
There are $\pre A^4 E'/(B B_1^*)$ quadruples since
$B\pre A$.

Ignore $f_*\mid b$ for this estimate. The mean over the first
quadruple and $\delta,\delta'$ of the square root of
the product of the three gcd's in \eqref{eq:kgcd} is
$\pre1$, with the full box volume $A^4 U^2$ in the
denominator. In fact apply Cauchy's inequality between
$(C,B_1)^{1/2}$ and the other factors. For every
divisor $l\mid C$, the primitive linear condition
modulo $l$ costs $\pre A^4/l$ quadruples, as $C\pre A$.
Summing with weight $l$ handles the first square.
For the second, hold the indices fixed. Both
$\vt D'_j$ are nonzero. Sum the gcd's over multiples
of divisors in the two independent dyads of length $O(U)$.

There are $\ll G_0/B_0$ choices of $g_0$,
and $O(D_0)$ choices of $d_0$. The sum of $E'$ over
the prime lists is $\pre L^4/C$. Indeed, sum over
$e\mid B_1^*$ with weight $e$, imposing $Ce\mid
\ell_1\ell_4-\ell_2\ell_3$ by \eqref{eq:primecong}
and $(B,C)=1$. This fixes one prime modulo $Ce\pre L$.
After division by $E_0$ the cost of
the second line of \eqref{eq:dual} is therefore
\[
             \pre \sqrt{J D_0G_1/Q_*}\, A^4/(B B_1^*) .
\]
This gives \eqref{eq:JW}. The square on $F_*$ in the
choice of $J_{\fw}$ accounts for dropping $f_*\mid b$
in this part of the proof.
\end{proof}

\subsect{Removing the conditions on the four indices}
For both the interval argument and the arbitrary
coefficients of Section~\ref{sec:matrices} we use the
following description. The sum to estimate for each
$\omega$ in the second line of \eqref{eq:dual} is
\begin{equation}\label{eq:opendual}
 \sum_{c\asymp J}\frac1{cq}\sum_{x\bmod cq}^*
  \sum_{k,k'} a_{\omega,\xi}(k)\ov{a_{\omega,\xi}(k')}
      \Phi\left(\frac{X_1\sqrt{kk'}}{cq}\right)
                             \e_{cq}(kx+k'y),\qquad y=\ov x.
\end{equation}
Extend the smooth product of the two cutoffs and $\Phi$
in $k/K,k'/K$ by zero and Fourier invert in both variables.
Denote the two new frequencies by $\eta_1,\eta_2$.
There is uniform rapid decay in both since
$K X_1/(cq)\asymp1$. The arguments of the two linear
phases are now obtained by the substitutions
\begin{equation}\label{eq:shift}
     x\longmapsto x+(\xi+\eta_1)cq/K,\qquad
     y\longmapsto y+(-\xi+\eta_2)cq/K.
\end{equation}
We may sum over all quadruples in the box satisfying
the arithmetic conditions in \eqref{eq:index}, allowing
$\Delta$ of either sign and also $\Delta=0$. Fourier
inversion restores zero for the extra terms.

To implement \eqref{eq:tests}, use M\"obius inversion
with $l\mid g_0$, replacing the first divisibility by
$l g_1g_2\mid B_1$. For fixed $l$ we can impose both
divisibilities by additive orthogonality using a
probability average of the phases
\begin{equation}\label{eq:char}
   \e_F(r_1 D'_1+r_2 D'_2),\qquad
      \mathbf r=\alpha'\ba_*+\lambda\bl_n\bmod F .
\end{equation}
Here $\alpha'$ is uniform on the multiples of $g_0/l$
modulo $F$, and $\lambda$ independently uniform modulo
$F$. The law of $\alpha'$ is independent of the slope.
For the conjugate copy we can likewise take a plus sign
by negating both parameters. Each coordinate of
$\mathbf r$ is uniform modulo $F$ by primitivity. The
sum over $l$ costs $\pre1$.

\subsect{Using the intervals}
\begin{prop}\label{prop:I}
In case $\fiI$, for $V>A$ the basic choice gives
$J\gg1$ and $P_1\pre 1/(F_* A)$. For $1\le V\le A$
we can take
\begin{equation}\label{eq:JI}
   J\gg J_{\fiI}=\frac{G B_1^* A^4}{C F_0^2 V^3},\qquad
   P_1\pre \frac1{F_*}
                  \left(\frac1V+\frac{(A/L)^4}{U^2}\right)
\end{equation}
in \eqref{eq:first}, allowing a polynomial in $1+|\xi|$
as there.
\end{prop}

\begin{proof}
Lemma~\ref{lem:norms} gives the assertion for $V>A$ and
also \eqref{eq:JI} with the basic choice if $J_{\fiI}\le1$
or $K/Q_*\ge J_{\fiI}$. Otherwise take $J=J_{\fiI}$.
It remains to estimate \eqref{eq:opendual}.

\subsect{The labels of the eight intervals}
Use Lemma~\ref{lem:arcs} with
\begin{equation}\label{eq:appl}
 u=|\delta'|,\quad v=|\delta|,\quad C'=c C g,\qquad
 m=C'uv,\quad T'=d_*\vt,\quad B'=d_*L/A .
\end{equation}
Thus $cq=g_0d_0mP$, $(P,T'uv)=1$ since $d_*<L$ for
large $Y$. We may take the unit $x$ and its inverse $y$
in \eqref{eq:opendual} modulo $mPF$. Indeed, before
removing the divisibility conditions, the phases in
$x,y$ have periods dividing both $cq$ and $mPF$, as
$k,k'$ are multiples of $d_0$. Average over inverse
units at the least common multiple, then project to
$mPF$. The uniform law on units projects to the uniform
law at each divisor. The factor $\ph(cq)/(cq)$ is at
most one. Only now remove the index conditions as above.

In the first pair, the coefficient of $x$ in $kx/(cq)$
per unit of $a_1,a_2$ is respectively
\[
  \frac{\sigma\sgn(\delta)\vt}{F C'u\ell_2},
                   \qquad
 -\frac{\sigma\sgn(\delta)\vt}{F C'u\ell_1}.
\]
In the second pair use $v,\ell_4,\ell_3$ and
$-\sigma\sgn(\delta')$ instead. For each of the four
geometric sums in the indices, reverse the phase sign
if necessary to make the coefficient involve the same
$T'$ after clearing $d_*$. Index the sums by the
prime in the denominator, interchanging positions
within each pair. With $\iota=(12)(34)$, their
arguments modulo one are
\[
   \frac{T'x+s+b_j r_j^*}{F d_* b_j},\qquad
   r_j^*=\epsilon_j d_*\ell_{\iota(j)} r_{\lceil j/2\rceil}
                               + F e_j \pmod{F d_*},
\]
where $\epsilon_1=\epsilon_2=\sigma\sgn(\delta)$,
$\epsilon_3=\epsilon_4=-\sigma\sgn(\delta')$ locally
in this formula. The integers $e_j$ come from the
linear modulation of $\nu$, with the appropriate
signs. They are fixed independently of the slope and
of the unit. By \eqref{eq:shift} and \eqref{eq:params},
the shift $s$ is common to the four sums and satisfies
\[
    |s|\le V'W',\qquad
    V'\asymp (1+|\xi|+|\eta_1|+|\eta_2|) V,\qquad W'=C'U F B'.
\]
Use the same construction at $y$, with a second
character row $\mathbf s$ and a second shift $s'$.

Subtract multiples of $F d_* b_j$ from $T'x+b_jr_j^*$
to obtain $X_j$ with $|X_j+s|\le F d_* b_j/2$.
Do the same for $Y_j$. By the geometric sum estimate
the product of the eight sums is bounded by
$O(A^8 w(\mathbf X)w(\mathbf Y))$ with the weights of
Lemma~\ref{lem:arcs}. This includes singleton intervals.
Within each pair $\ell_j r_j^*$ is constant modulo $F$,
so \eqref{eq:link} holds. For fixed $x,\mathbf X$ the
row $\mathbf r\bmod F$ is unique if it exists. In fact
$(X_j-T'x)/b_j$ fixes $r_j^*\bmod Fd_*$. Subtract
$Fe_j$ and divide by $d_*$ in the integers before
inverting the prime modulo $F$. This works also when
$(F,d_*)>1$.

\subsect{Solving for the slope and the lift}
Here we use the average over the two copies of
\eqref{eq:char}. Fix the two parameters of type
$\alpha'$, calling them $\alpha',\alpha''$. Write
\[
  x=x_*+mP t',\qquad y_*\equiv\ov{x_*}\pmod{mPF},
  \qquad y\equiv y_*-mP y_*^2 t'\pmod{mP g}.
\]
The projection $x_*\bmod mP$ is uniform over units,
and $t'$ is independently uniform modulo $F$ since
every prime of $F$ divides $m$. The formula for $y$
uses only $g\mid m$.

Fix $\mathbf X,\mathbf Y$ and the projected unit.
The required rows vary modulo $g$ with $t'$ as
\begin{equation}\label{eq:rows}
  \mathbf r(t')=\mathbf r_0-\sigma\vt t'\ba_*,
       \qquad
  \mathbf s(t')=\mathbf s_0+\sigma\vt y_*^2 t'\ba_* .
\end{equation}
Indeed, for the first coordinate use
$mP/(C'u\ell_1)=v\ell_2\ell_3\ell_4$ and the formula
for $r_1^*$. The other coordinate uses
$mP/(C'v\ell_3)=u\ell_1\ell_2\ell_4$. If the rows for
some lift exist, subtracting its translation gives
the rows at zero. They are independent of $n$.

Denote the determinant of two rows by $[\, ,\,]$ and put
\[
   p'=[\ba_*,\bl_0],\qquad
   d_x=[\ba_*,\mathbf r_0],\qquad
   d_y=[\ba_*,\mathbf s_0],\qquad
   D'=(g,p'),\quad U'=(g,d_y+y_*^2 d_x).
\]
For \eqref{eq:char} to hold at both rows,
\eqref{eq:intform} and \eqref{eq:rows} require
\begin{align}
  [\bl_0,\mathbf r_0-\alpha'\ba_*]+n d_x+\sigma\vt p't'
                               &\equiv0\pmod g,\notag\\
  [\bl_0,\mathbf s_0-\alpha''\ba_*]+n d_y-\sigma\vt y_*^2p't'
                               &\equiv0\pmod g.       \label{eq:two}
\end{align}
Add $y_*^2$ times the first equation to the second.
This leaves at most $U'$ choices of $n\bmod g$, then
at most $D'$ of $t'\bmod g$ since $(\vt,g)=1$.
For each lift of $t'$ to $F$, the two parameters
$\lambda\bmod F$ are fixed by the required rows by
primitivity. Thus, for these vectors and projection,
summing over the slopes and averaging in the lifts
and the two character parameters costs at most
\begin{equation}\label{eq:price}
                         D'U'/(gF^2).
\end{equation}

The two gcd's can be paid for in the count of vectors.
Indeed $D'\mid d_x,d_y$ by \eqref{eq:char}, since
$[\ba_*,\bl_n]=p'$, so $D'\mid U'\mid g$.
The formulas for $r_1^*,r_3^*$ show
\[
   (X_1-X_3)/C'\equiv
          \sigma\sgn(\delta\delta')d_* d_x\pmod g ,
\]
and similarly with $Y_1-Y_3,d_y$. Thus \eqref{eq:extra}
holds with $\omega_0=y_*^2\bmod g$. This residue is
known from $x_*\bmod m$ alone, before the primes are
chosen. We may sum over all $D'\mid U'\mid g$, at
cost $\pre1$. For the terms with no exact product in
Lemma~\ref{lem:arcs}, \eqref{eq:arcs} now cancels
$D'U'$ in \eqref{eq:price}. For the other terms simply
use $D'U'\le g^2$.

\subsect{Summing the count}
Fix $c,g_j,d_0,\delta,\delta'$ and sum over the primes
and slopes. Dropping \eqref{eq:primecong}, we have
the following bound apart from the Fourier factor,
\begin{equation}\label{eq:rawI}
 \pre \frac{A^8}{m L^4}\left(
   \frac{(V')^2 m F^2(B')^8}{g}
    + g(v h_u+u h_v)L^2 (B')^4 + \frac{ghL^4}{F^2}\right).
\end{equation}
Here $1/\ph(mP)\pre1/(m L^4)$, and the last term of
\eqref{eq:exactarcs} is absorbed by the first of
\eqref{eq:rawI} since $g\le F$. Integration of the
rapidly decreasing majorant replaces $V'$ by $V$
at cost $O((1+|\xi|)^2)$. In using divisor bounds
in Lemma~\ref{lem:arcs} one can either truncate
the Fourier parameters at $Y^\eps$ or allow a fixed
power of them in these bounds.

We have $\pre G/B$ choices of
$g_0,g_1,g_2$. In all three terms we keep the gain
$1/F_*$ in the count of $d_0,\delta,\delta'$.
For the last two terms we also need
\[
 h_u,h_v\le h\le
 d_* (\vt,C)(\vt,c)(\vt,u)(\vt,v)
\]
since $(\vt,g)=1$. The first two factors are $\pre1$.
The mean of the last three gcd's is $\pre1$ on their
dyads, retaining the gain $1/F_*$. Indeed distribute
$f_*$ among $d_0,u,v$ as in Lemma~\ref{lem:norms}.
As $f_*\mid g$, every assigned divisor is coprime to
$\vt$. Thus a divisor of $\vt$ imposed on $u$ or $v$
gives the product of the two reciprocal divisor bounds
in counting multiples. The variable $c$ is unrestricted
within its dyad.

Divide the total of \eqref{eq:rawI} by $E_0$.
In the first term the sum over $c$ costs $O(J)$ and
we lose $C$ from the count of prime lists. In the last
two terms $m=cCguv$ supplies this $C$ and the sum of
$1/c$ is bounded. Using $B_0/B=1/B_1^*$ gives
\[
   \pre\frac1{F_*B_1^*}
     \left(\frac{J C V^2 F_0^2}{G A^4}
          +\frac1{L^2 U}+\frac{(A/L)^4}{F_0^2 U^2}\right)
\]
apart from the modulation factor. The first term
in parentheses is $B_1^*/V$. The second is $O(1/V)$
since $V\le A\le L$. This proves \eqref{eq:JI}.
\end{proof}

%% file: orbital.tex
\section{Counting matrices at a rational abscissa}\label{sec:orbital}

We now turn to the second large sieve. Its Poisson
frequencies will lead to matrices of determinant one.
We give the particular count we need, with the
dependence on the height of the point. The proof uses
the relation between a short count and a density bound
in the method of Sarnak and Xue \cite{SX}. See also
\cite{GKdensity} and the automorphic kernel estimates
and applications of Grimmelt and Merikoski
\cite{GKSectors,GQ}.

On the upper half-plane $\HH$ use hyperbolic measure
$\dd\mu=\dd x\dd y/y^2$ and distance $\dist$.
For $\gamma\in\SL_2(\R)$ write
$|\gamma|_w=\exp(\dist(w,\gamma w)/2)$. We work
modulo sign in counts, at the cost of a factor two.

\begin{lem}\label{lem:orbital}
Let $P_0\mid R_0$ be positive integers, $P_0\mid t_0$
with $t_0\in\ZZ$, and
\[
  w=-t_0/R_0+\ii y,\qquad
             \cY=1+y+(R_0y)^{-1},\qquad y>0 .
\]
For $X\ge P_0$ one has
\begin{equation}\label{eq:orbit}
  \#\{\gamma\in\Gamma_0(R_0):|\gamma|_w\le X\}
 \ll_\eps X^\eps\left(\frac{X^2}{R_0}
                +\cY X(X/P_0)^{2\theta}\right).
\end{equation}
\end{lem}

\begin{proof}
First we show for $V\ge1$ that the count at $V$ is
\begin{equation}\label{eq:smallorb}
          \ll_\eps V^\eps(V^2/P_0+\cY V).
\end{equation}
Conjugate $\left(\begin{smallmatrix}a&b\\jR_0&d\end{smallmatrix}\right)$
by translation by $t_0/R_0$ and then dilation by $1/y$.
The new diagonal entries are $x=a+jt_0$ and $z=d-jt_0$.
The lower left entry is $jR_0y$. All entries have size
$O(V)$, by the hyperbolic distance formula at $\ii$.
When $j\ne0$,
\[
                 P_0\mid xz-1,\qquad j\mid xz-1 .
\]
If $xz\ne1$, choose $xz-1$ as a nonzero multiple of
$P_0$ of size $O(V^2)$, then $x,z,j$ by factorization.
Here $xz\ne0$ unless $P_0=1$ and $|j|=1$.
In that special case with $xz=0$ there are $O(V)$
pairs. In every case the remaining entry is determined.
If $xz=1$, the two diagonal entries are signs and the
cost is $O(1+V/(R_0y))$. Finally $j=0$ gives translations,
with $O(1+Vy)$ choices up to sign. This proves
\eqref{eq:smallorb}.

For $V\ge1$ put $T=\log V+2$. Periodize the indicator
of the hyperbolic ball of radius $T$ about $w$ on
$\Gamma_0(R_0)\backslash\HH$. Its squared norm is the
sum over $\gamma$ of the areas of intersection of two
balls of radius $T$ centered at $w,\gamma w$. The
area is zero for $|\gamma|_w>e^2 V$, bounded below
by a positive constant for $|\gamma|_w\le V$, and at most
$O(V/|\gamma|_w)$ throughout. Indeed the intersection
contains a ball of radius one about the midpoint in
the second case. For any point of the intersection
at distance $u$ from the midpoint,
\[
       \cosh u\le\frac{\cosh T}{\cosh(\dist(w,\gamma w)/2)}
\]
by adding the two hyperbolic cosine laws.

We recall the spectral calculation for radial convolution
on a congruence surface, using the spectral expansion
and spherical transform as in \cite{IwaniecSpectral}.
The transform of the ball at eigenvalue $1/4-\nu^2$
is
\begin{equation}\label{eq:sphere}
 h_T(\nu)=\int_0^T\int_{-\pi}^{\pi}
     (\cosh u-\sinh u\cos v)^{-1/2-\nu}
                          \sinh u\dd v\dd u .
\end{equation}
One can obtain the multiplier by averaging the
eigenfunction $\operatorname{Im}(z)^{1/2+\nu}$ about
$\ii$, since the smooth radial eigenfunction is
determined by its value there. For $0\le\nu\le1/2$
we have
\[
      e^{(1/2+\nu)T}\ll h_T(\nu)
                 \ll (1+T)e^{(1/2+\nu)T}\qquad(T\ge2).
\]
For the lower bound use the last unit of radial
integration and $|v|\le e^{-u}$. For the upper use
$\cosh u-\sinh u\cos v\asymp e^{-u}+e^u v^2$
for $u\ge1$, splitting at $|v|=e^{-u}$. For purely
imaginary $\nu$ the upper bound with $\nu=0$ holds
in modulus.

Now take $V=P_0$. By dyadic summation of
\eqref{eq:smallorb} with the intersection estimate,
the squared norm is $\ll_\eps \cY P_0^{1+\eps}$.
Each Fourier coefficient of the periodized ball in
the spectral expansion is obtained by unfolding, with
multiplier \eqref{eq:sphere}. Hence by positivity
\begin{equation}\label{eq:point}
       \sum_{f(R_0)}^{\exc}P_0^{2\theta_f}|f(w)|^2
                         \ll_\eps \cY P_0^\eps .
\end{equation}

For $V=X$ first convolve the ball on the plane with
a fixed smooth nonnegative radial function of mass one
supported within radius $1/2$. The periodized squared
norm still majorizes a constant times the desired count,
by the midpoint argument. The constant eigenfunction
contributes $O(X^2/R_0)$ by the volume of the quotient.
The tempered contribution, including the continuous
spectrum, is $O(X(1+\log X)^2\cY)$ by the upper bound
in \eqref{eq:sphere}. Indeed the squared norm for the
fixed smoothing function alone is $O(\cY)$ by unfolding
and \eqref{eq:smallorb} at bounded size. Finally
\eqref{eq:point} and $\theta_f\le\theta$ handle the
remaining spectrum at cost
$\ll_\eps X^{1+\eps}\cY(X/P_0)^{2\theta}$ after a
change of $\eps$. These estimates prove \eqref{eq:orbit}.
\end{proof}

%% file: second.tex
\section{The large sieve for the phases of the slopes}\label{sec:second}

In this section put
\[
  W_0=G_0/B_0,\quad W_1=G_1/B_1^*,\quad W=W_0W_1,\qquad
  \cE=(CG)^{2\theta}(D_0/D^2)^{1-2\theta},\qquad
  y_*=\frac{D^2}{D_0H}.
\]
Thus $G\asymp BW$ and $W_0,W_1\gg1$ up to absolute
factors. We will use two choices in \eqref{eq:second}.
For the first we need only the multiplicity argument of
\cite[Theorem~4.1]{PascadiFractions} as applied in
\cite{Arzeno}. For the second we count the triples
in that argument by Lemma~\ref{lem:orbital}.

\begin{prop}\label{prop:second}
For all $i$ we may take
\begin{equation}\label{eq:Xb}
       X_2=\frac{G_0 D^2 L_i}{D_0 B_0 C_i},\qquad P_2\pre1
\end{equation}
in \eqref{eq:second}. For $i=0$ on a block
\eqref{eq:f} we may also take
\begin{equation}\label{eq:Xfull}
       X_2=Q_*/F_*,\qquad
       P_2\pre W_1\left(1+F_*^{1-2\theta}(1+y_*)\cE\right).
\end{equation}
\end{prop}

\begin{proof}
We first record exactly what must be counted. Write
$X=X_2$ and absorb the phase sign by using $t$ or $-t$.
Apply \eqref{eq:dual} to the smooth weights
$\chi(h/H)\e_q(ht)\e(\eta h/H)$ for each tuple.
Write $j$ for the complementary modulus $c$ of the
lemma. Open the Kloosterman sum and apply Poisson
summation in both indices, as in
\cite[pp.~34--35]{PascadiFractions}. The two linear
coefficients before summation have numerators
$r+jt,\ov r-jt$ over $jq$. Thus the resulting
frequencies satisfy
\begin{equation}\label{eq:poitriple}
     j\asymp HX/Q_*,\qquad (x-jt)(z'+jt)\equiv1\pmod{jq}.
\end{equation}
The contribution per solution for each tuple is bounded
for any fixed $a>0$ by
\[
   \ll_a \frac H X (1+|\eta|)^a
                  \left(1+\frac{|x|+|z'|}{X}\right)^{-a}.
\]
Indeed the prefactor is $H^2/(jq)$ and the test in
the two rescaled variables is a smooth compactly
supported function times a linear phase. The derivative
bounds are uniform apart from the indicated factor.

Count with $|x|,|z'|\le D' X$, $D'\ge1$. It suffices to
allow a factor polynomial in $D'$, by summing dyadic
ranges with $a$ large. In what follows we suppress this
factor and that in $1+|\eta|$. Divisor bounds on
integers involving $D'$ also cost at most such a factor.
The norm term costs $\pre H\Omega_i$ by \eqref{eq:norms}
and $H\pre Q_*$. For $x\equiv\pm1\bmod j$ there
are $O(1+D'X/j)$ choices of $x$ for either sign and
$O(1+D'X/(jq))$ choices of $z'$ per $x$. Summing
over $j$ gives $\pre X$ per tuple since $1\ll H\pre Q_*$,
which is admissible. It remains to multiply by $H/X$
the count with $j\nmid x\pm1$ for both signs.

\subsect{The multiplicity estimate}
Here $j\mid xz'-1\ne0$, giving $\pre X^2$ triples
$j,x,z'$. Fix one. Since $P g_0\mid t$ and $P g_0\mid q$,
we have $P g_0\mid xz'-1$. Thus there are $\pre1$
choices of $g_0$ and the four primes, even with repetitions.
There are $O(W_1)$ choices of $g_1$ and $\pre1$ of $g_2$.
For the positive choice of sign of $t$, put
\[
              t_1=g_0g_2\ell_3\ell_2,\qquad
              t_2=g_0g_2\ell_1\ell_4 .
\]
For the negative choice negate both. By \eqref{eq:slope},
$t\equiv t_1\bmod Cd$ and $t\equiv t_2\bmod Cd'$.
Hence
\begin{equation}\label{eq:divxt}
   Cd\mid(x-jt_1)(z'+jt_1)-1,\qquad
   Cd'\mid(x-jt_2)(z'+jt_2)-1 .
\end{equation}
Neither right side vanishes since $j\nmid x\pm1$.
This leaves $\pre1$ choices of $d_0,\delta,\delta'$.
Allow $O(G)$ slopes. The total is
$\pre H X G W_1$, admissible in \eqref{eq:Xb}
since $X G W_1\asymp\Omega_i$. This argument uses an
upper bound for the mass. It requires no lower bound for
the size of the family.

\subsect{A count at a lower level}
Take $X=Q_*/F_*$ in the second assertion. Fix the
primes and $g_0,g_1,g_2$, then fix
\[
      P_0=P g_0,\qquad R_0=P_0 C g,\qquad t_0=t\bmod R_0.
\]
We have $P_0\mid t_0$ and $t_0\equiv t_1\bmod C$.
Since $(P_0,C)=1$, there are at most $g$ choices of
$t_0$. With these fixed, \eqref{eq:poitriple} gives
a matrix in $\Gamma_0(R_0)$,
\[
   \begin{pmatrix}
        x-jt_0 & ((x-jt_0)(z'+jt_0)-1)/(jR_0)\\
        jR_0 & z'+jt_0
   \end{pmatrix}.
\]
This determines the triple. At $w=-t_0/R_0+\ii y$,
$y=Q_*/(H R_0)\asymp y_*$, the conjugated entries are
$x,z',jR_0y,(xz'-1)/(jR_0y)$. They are all
$O((D')^2X)$ since $jR_0y\asymp X$. We have
$X\gg R_0$ by $F_*\ll D^2/D_0$ and
$1+y+(R_0 y)^{-1}\pre 1+y_*$. Lemma~\ref{lem:orbital}
now gives at most
\[
        \pre X^2/R_0+(1+y_*)X(X/P_0)^{2\theta}
\]
triples per fixed choice. Recover $d_0,\delta,\delta'$
in $\pre1$ ways by \eqref{eq:divxt}. The original slope
is fixed modulo $C b$ by \eqref{eq:slope} and modulo
$C g$ by $t_0$, since the multiplier of $z$ in
$t/P_0$ is a unit modulo $Cg$. The number of lifts
modulo $C b g$ is at most
\[
               (b,g)\le f_*\,g_1/B_1^*\ll F_* W_1 .
\]
The cost of the initial choices is $\pre G^2 L^4/(BC)
=\Omega_0 D_0/D^2$, including the choice of $t_0$.
Multiply the last count of triples by this, by the
number of lifts and by $H/X$. Since
$X/R_0\asymp D^2/(D_0 F_*)$, the two terms give
$H\Omega_0$ times the two terms in \eqref{eq:Xfull}.
This proves the proposition.
\end{proof}

%% file: powers.tex
\section{The cost of the two steps}\label{sec:powers}

We finish the proof of Theorem~\ref{th:interval}.
For $\cF$ defined in \eqref{eq:F} we will prove
\begin{equation}\label{eq:targetWI}
   \frac{T_0^2\cF}{A^2 L^{10}}\pre 1+\left(\frac{Y^2}{L^{12}}\right)^\theta
            +\left(\frac{Y^2\cJ}{L^8}\right)^\theta,\qquad
   \cJ_{\fw}=\frac{A^8}{L^6T_0^6},\quad
   \cJ_{\fiI}=\frac1{T_0 A^4}
\end{equation}
with the corresponding choice of $\cJ$. For the first two
terms \eqref{eq:Fgoal} follows from $L^6\ll Y$ and
$2\theta<1$. For the last it requires
\[
             L^{6-8\theta}\cJ^\theta\pre Y^{1-2\theta}.
\]
Raising to the power $32$ gives exactly
\eqref{eq:Wcond} and \eqref{eq:Icond} respectively.

\subsect{Common factors}
At $H=H_*$ the factor in front of the parentheses
of \eqref{eq:trace}, multiplied by the factors in
\eqref{eq:F} and in our normalization, is
\begin{align}
  &\frac{T_0^2}{A^2L^{10}}\frac{BD_0}{C G^2D^2}
                   S\sqrt{R H_* E_i\Omega_i}
  \as \frac{(C/C_i)L^{-i}}
               {W_0 W_1^{3/2}\sqrt{G_2}D_0p^2}.       \label{eq:pref}
\end{align}
We used $D=L/(Gp)$ and $T_0^2\as BC$.
Also
\begin{equation}\label{eq:ratio}
    \frac{S C_*^2}{H_* Q_*}
        \asymp \frac{N^2}{L^8}\frac{p^4 D_0^2}{G_0 C^2 G_2}.
\end{equation}
We can take $H=H_*$ for an upper bound up to the
agreed losses. In \eqref{eq:Xb} this follows from
$\theta<1/2$. In \eqref{eq:Xfull} the term with
$\sqrt{y_*}$ requires for $\tau=0,\theta$
\[
  \frac{H^{1/2-\tau}\sqrt{y_*}}{H_*^{1/2-\tau}}
   \ll\left(\frac{G_2}{CG L^2}\right)^{1/2-\tau}
                         (D^2/D_0)^\tau
   \pre L^{-1/2+3\tau}\ll1 .
\]
Here $G_2\ll T_0L$, $T_0^2\pre CG$, $D\pre L$.

\subsect{Coincidences and the regular terms}
For $i=1,2$ take the basic choice on the first side
and \eqref{eq:Xb} on the second. We have
$P_{\rm reg}\pre1$, $P_1\pre\mathfrak m_i$, $P_2\pre1$.
By \eqref{eq:ratio},
\[
  \frac{S C_*^2}{H_* X_2 J}
       \pre\frac{Y^2}{L^8}\frac{p^4D_0^2 G_1 B_0 L^i}{G_2}.
\]
Use $G_1 B_0\ll WT_0$, $T_0\pre\sqrt L$ and
\[
   \sqrt{\mathfrak m_1}\pre\sqrt{WpD_0},\qquad
   C\sqrt{\mathfrak m_2}\pre L .
\]
After extracting $(Y^2/L^{12})^\theta$, the powers
of $W,p,D_0,G_2$ in the product with \eqref{eq:pref}
are nonpositive and the remaining power of $L$ is
at most $-1+(4+i+1/2)\theta<0$. The part without
the quotient is smaller than the required bound by
the same two inequalities. For $i=0$ the regular
term is immediate from \eqref{eq:pref}.

\subsect{Four distinct primes}
We work on a block \eqref{eq:f} and take
\eqref{eq:Xfull}. In both Propositions~\ref{prop:W}
and \ref{prop:I} we have $P_1\pre1/F_*$. Thus the
part arising from the $1$ in the maximum in
\eqref{eq:trace} costs at most
\[
     \pre\frac{1+\sqrt{\cE}}{W\sqrt{G_2}D_0p^2}\pre1 .
\]
For the last inequality note that $T_0\pre WpD$ by
$T_0^2\pre L$ and $G\as T_0 W$, so that
\begin{equation}\label{eq:arE}
   \sqrt{\cE}\pre W^{3\theta}p^{2\theta}
                   D_0^{1/2-\theta}D^{-1+4\theta}.
\end{equation}
It remains to bound
\begin{equation}\label{eq:cost}
  \frac1{W\sqrt{G_2}D_0p^2}
    \left(\frac{Y^2}{L^8}
       \frac{p^4D_0^2}{G_0 C^2 G_2 J}\right)^\theta
        \sqrt{P_1}\left(F_*^\theta+F_*^{1/2}\sqrt{\cE}\right).
\end{equation}
This follows by inserting \eqref{eq:Xfull} and
\eqref{eq:ratio}, cancelling $\sqrt{W_1}$ against
the extra factor in \eqref{eq:pref}.

\subsect{Case W}
Insert \eqref{eq:JW} in \eqref{eq:cost} and divide by
$(Y^2\cJ_{\fw}/L^8)^\theta$. Since
\[
  Q_*\asymp \frac{C L^6}{G_1p^2D_0},\qquad
  \frac{T_0^6 G_1^2}{B^2 C^3G_0}\as
                      \frac{(B_1^*)^3 W_1^2}{W_0},
\]
the remaining expression is at most
\begin{align}
  &\pre W_0^{-1-\theta}W_1^{-1+2\theta}
       (B_1^*)^{-1/2+3\theta}G_2^{-1/2-\theta}
        D_0^{-1+4\theta}p^{-2+6\theta}\notag\\
  &\hspace{35mm}\cdot
                 (F_*^{-1/2+3\theta}+F_*^{2\theta}\sqrt{\cE}).
                                                     \label{eq:costW}
\end{align}
The first term is bounded. For the other use
$F_*\ll D^2/D_0$ in \eqref{eq:arE} to obtain
\[
    F_*^{2\theta}\sqrt{\cE}
       \pre W^{3\theta}p^{2\theta}D_0^{1/2-3\theta}
                                   D^{-1+8\theta}.
\]
All exponents after multiplication by the first line of
\eqref{eq:costW} are nonpositive. This proves
\eqref{eq:targetWI} in case $\fw$.

\subsect{Case I}
For $V>A$ take the basic choice with $P_1\pre1/(F_* A)$.
After extracting $(Y^2\cJ_{\fiI}/L^8)^\theta$ the
factor $T_0^\theta$ is absorbed by $C^{-2\theta}$
and $A^{4\theta}$ by $A^{-1/2}$. The
remaining expression is bounded by
\[
      \pre W^{-1}G_2^{-1/2}D_0^{-1+2\theta}
                                  p^{-2+4\theta}(1+\sqrt{\cE}),
\]
which suffices by \eqref{eq:arE}.

For $1\le V\le A$ insert \eqref{eq:JI}. We use
$G T_0/(G_0 C B_1^*)\as W_1$ and
$(A/L)^2\ll T_0^{-2}$. After extracting the same
factor the result is at most
\begin{align}
 &\pre W_0^{-1} W_1^{-1+\theta}
       G_2^{-1/2+\theta}D_0^{-1+2\theta}p^{-2+4\theta}
                                                       \notag\\
 &\hspace{21mm}\cdot V^{3\theta}
       \left(V^{-1/2}+\frac{T_0^{-2}}U\right)
                    (1+\sqrt{\cE}).                   \label{eq:costI}
\end{align}
The first term uses $3\theta<1/2$ and \eqref{eq:arE}.
For the second use
\[
    V\le A\pre WpD_0 U,\qquad
    T_0^{-2}(1+\sqrt{\cE})\pre W^\theta D_0^{1/2-\theta}.
\]
The exponents of $W_0,W_1,D_0,p,U$ are now at most
$-1+4\theta,-1+5\theta,-1/2+4\theta,-2+7\theta,
-1+3\theta$, respectively. All are negative. This proves \eqref{eq:targetWI}
in case $\fiI$ and completes the proof of
Theorem~\ref{th:interval}.

%% file: square.tex
\section{A mean square over matrices of square determinant}\label{sec:square}

For Theorem~\ref{th:any} we need a different first large
sieve. The link between the two primes in each pair is
now a matrix with integer entries. We average a squared
matrix coefficient in a representation of a finite group.
The projection onto constant functions will contribute
the reciprocal of the dimension. We bound the orthogonal
part by an operator on the hyperbolic plane. For the use of finite
group representations with Kloosterman sums see
\cite{Pascadi}. The real and finite place bounds needed
together here are those of Kim and Sarnak \cite{Kim},
see also \cite[Theorem~1]{BBram}. For a related use of
Hecke operators in the problem with a prime multiplier,
see \cite[\S2]{ArzenoHecke}. Here the operator has
square index and acts on functions of principal level.

\begin{thm}\label{th:mat}
Let $\pi$ be an irreducible unitary representation of
$\SL_2(\ZZ/l\ZZ)$, $l\ge2$, of dimension $d_\pi$,
trivial on $-I$. For $(r,l)=1$, $r>0$ integral, let
$\cM_r$ be the set of all integral two by two matrices
of determinant $r^2$. For $M'\in\cM_r$ use the notation
$\pi(M')=\pi(\ov r M'\bmod l)$, and let $\|M'\|$ denote
the maximum absolute entry. Uniformly for $R'\ge r$,
\begin{align}
  \sum_{\substack{M'\in\cM_r\\\|M'\|\le R'}}
       |\langle\pi(M')f,h\rangle|^2
  &\ll_\eps (R')^{2+\eps}
          \left(\frac1{d_\pi}+(R')^{-1+2\theta}\right)
                               \norm f^2\norm h^2 .     \label{eq:mat}
\end{align}
The implied constant is independent of $l$ and $\pi$.
\end{thm}

\begin{proof}
Put $\rho=\pi\otimes\ov\pi$, identified with the
action by conjugation on the space of endomorphisms
of $\pi$, with its Hilbert--Schmidt norm. Take
$\Gamma=\SL_2(\ZZ)$ and work on vector-valued
functions $F'$ on $\HH$ with
$F'(\gamma z)=\rho(\gamma)F'(z)$, square integrable
on a fixed fundamental domain $\cD$ of $\Gamma$.
Both signs give the same action. The components are
invariant under $\Gamma(l)$, and the integral of the
squared norm on that cover is the one on the base
multiplied by the degree of the cover. The same
factor occurs for the image of any operator preserving
equivariance.

\subsect{Two operators}
Let $K_T$ be convolution on the plane with the ball of
radius $T\ge2$, and define
\begin{equation}\label{eq:hecke}
 \cH_r F'(z)=\frac1r\sum_{M'\in\Gamma\backslash\cM_r}
                           \rho(M')^{-1} F'(M'z).
\end{equation}
The summands are independent of representatives by
equivariance. Right multiplication permutes the cosets
and gives equivariance of the result. Both operators
preserve the space of constant functions and its
orthogonal complement. We claim the operator bounds
\begin{equation}\label{eq:ops}
\begin{array}{c|cc}
     &\text{constants}&\text{orthogonal complement}\\ \hline
 K_T &\ll e^T &\ll(1+T)e^{(1/2+\theta)T}\\
 \cH_r &\ll_\eps r^{1+\eps}&\ll_\eps r^{2\theta+\eps}.
\end{array}
\end{equation}
The first line follows from \eqref{eq:sphere} on the
congruence cover. The mean of an equivariant function on
the cover is fixed by $\rho$, so orthogonality to
equivariant constants removes all scalar constant terms.

For the second line, choose the representatives in
\eqref{eq:hecke} to be $rI\bmod l$. This is possible
by surjectivity of reduction from $\Gamma$, which
also follows by elementary row operations over the
prime powers and the Chinese remainder theorem. The
representatives now describe exactly the left classes
under $\Gamma(l)$ of matrices in that residue. Hence
\eqref{eq:hecke} acts componentwise on the cover.
Conjugation by $\operatorname{diag}(1,l)$ takes the group to
$\Gamma_0(l^2)\cap\Gamma_1(l)$ and the matrices to
those of determinant $r^2$ with lower left entry divisible
by $l^2$ and both diagonal entries $r\bmod l$.
Decompose under $\Gamma_0(l^2)$ into characters
$\chi\bmod l$, with $F'(\gamma z)=\chi(\gamma_{22}) F'(z)$
for a scalar component in the corresponding space.
See \cite[\S\S3.1, 3.5]{HumphriesDensity} for these
conventions.

To check the precise Hecke operator, use the triangular
representatives
$\left(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\right)$
with $ad=r^2$, $a,d>0$ and $b\bmod d$.
The matrices in each left $\Gamma$ class with lower
left entry divisible by $l^2$ form its $\Gamma_0(l^2)$
orbit since $a$ is prime to $l$. To impose both
diagonal entries $r\bmod l$ choose the left multiplier
with lower right entry $r/d\bmod l$. Such a multiplier
exists by surjectivity of the lower right entry map
onto $(\ZZ/l\ZZ)^\times$, whose kernel here is
$\Gamma_0(l^2)\cap\Gamma_1(l)$. Its weight is
\[
             \chi(r/d)=\ov{\chi(r)}\chi(a).
\]
Thus on this space the operator is $\ov{\chi(r)}T_{r^2}$
with the $1/r$ normalization. This also proves the
claimed invariance of the decomposition into constants
and their complement. The eigenvalues on oldforms and
newforms have modulus at most $\tau(r^2)r^{2\theta}$
by the unramified bound, and those on the continuous
spectrum at most $\tau(r^2)$ by the Eisenstein formula
in \cite[\S3.1]{HumphriesDensity}. These bounds apply
in an orthogonal spectral decomposition for the good
Hecke operators. For constants count
$\sum_{ad=r^2}d/r$. This proves \eqref{eq:ops}.
In particular the sum includes the imprimitive matrices.

\subsect{Unfolding the square}
Take $f,h$ of norm one. Choose a fixed nonnegative
smooth function $b$ of mass one with compact support
in the interior of $\cD$. Extend $b(z)f\otimes\ov f$
and $b(z)h\otimes\ov h$ by equivariance, obtaining
$F_f,F_h$ of bounded norm. The constants are multiples
of the identity by irreducibility. The projections of
the two functions on this space have norm $O(d_\pi^{-1/2})$
since the unit invariant vector is $I/\sqrt{d_\pi}$.

In $r\langle\cH_r K_T F_h,F_f\rangle$ unfold the plane
integral in $K_T$ into translates of $\cD$. This gives
\begin{equation}\label{eq:unfold}
 \sum_{M'\in\cM_r/\{\pm1\}} |\langle\pi(M')f,h\rangle|^2
  \iint_{\cD^2} b(z)b(w)
       \indc{\dist(M'z,w)\le T}\dd\mu(z)\dd\mu(w).
\end{equation}
Indeed a translate $\gamma w$ replaces the representative
by $\gamma^{-1}M'$ in both the distance and the
representation. The tensor product gives the squared
modulus. Every term is nonnegative.

Take $T=2\log(R'/r)+c_2$ with a sufficiently large
absolute constant $c_2$. The integral is one when
$\|M'\|\le R'$ since
\[
       \cosh\dist(M'\ii,\ii)
                =\frac{\sum_{a,b}(M'_{ab})^2}{2r^2}
\]
and the supports are fixed. By \eqref{eq:ops} the
expression \eqref{eq:unfold} is at most
\[
    \ll_\eps r^{2+\eps}e^T/d_\pi+
         r^{1+2\theta+\eps}(1+T)e^{(1/2+\theta)T}.
\]
Substitute $T$ and decrease $\eps$. Restoring the two
signs gives \eqref{eq:mat}.
\end{proof}

%% file: matrices.tex
\section{Pairing the prime components}\label{sec:matrices}

In the remainder of the proof of Theorem~\ref{th:any}
we have $B=C=T_0=1$. Put $b_*=1-2\theta=25/32$.
For a positive integer $m$ let $\E^*_{x\bmod m}$ denote
expectation over its units with the uniform measure.

\begin{lem}\label{lem:pair}
Fix two distinct primes $p_1,p_2\sim L$ prime to $\vt$,
two signs $\epsilon_i$, and four sequences $u_i,v_i$,
each supported on $1,\ldots,p_i-1$ with norm at most
one in $\ell^2$. Suppose $0<|\vt|\ll\cR$, $\cR\gg1$.
For a unit $x_0\bmod m$, $m\asymp\cR$, let $W(m,x_0)$
be the conditional expectation over units $x\bmod m p_1p_2$
above $x_0$ of
\begin{equation}\label{eq:cond}
    \prod_{i=1,2}
     \left(\sum_a u_i(a)\e\left(\frac{\epsilon_i\vt a x}{m p_i}\right)\right)
     \left(\sum_b v_i(b)\e\left(\frac{\epsilon_i\vt b y}{m p_i}\right)\right),
         \qquad y=\ov x\bmod m p_1p_2.
\end{equation}
Then
\begin{equation}\label{eq:pair}
       \sum_{m\asymp\cR}\ \sum_{x_0\bmod m}^* |W(m,x_0)|^2
             \pre \cR^2(L^{-2}+\cR^{-b_*}).
\end{equation}
This includes $m$ divisible by either or both primes.
\end{lem}

\begin{proof}
Choose $0\le X_0,Y_0<m$ congruent to
$\vt x_0,\vt\ov{x_0}\bmod m$ and put
\[
 t'=(X_0Y_0-\vt^2)/m,\qquad
          M'=\begin{pmatrix}Y_0&t'\\ m&X_0\end{pmatrix}.
\]
This is an integral matrix of determinant $\vt^2$.
For $p=p_i$ write
$\vt x=X_0+m j$, $\vt y=Y_0+m j'\bmod mp$.
For the two primes the coordinates $j$ are independent,
uniform on the finite line except for the exclusion
$X_0+mj\equiv0\bmod p$. Indeed the parameters of the
lifts of $x_0$ are independent modulo $p_1,p_2$ before
restriction to units, and the change to $j$ has invertible
slope $\vt$. For $p\mid m$ there is no excluded finite
point. Multiplying the congruences and dividing in the
integers by $m$ before reduction modulo $p$ gives
\begin{equation}\label{eq:mob}
        j'=-\frac{Y_0 j+t'}{m j+X_0}=-M'\cdot j\pmod p ,
\end{equation}
where the dot is the fractional linear action. In
particular no division by $m$ modulo $p$ was used.

For each of the four factors separate the phase involving
$X_0/m$ or $Y_0/m$ by its exponential series. For
example, after extracting $(X_0/m)^s$ and
$(2\pi\ii\epsilon_i)^s/s!$, the corresponding vector
on $\PP^1(\F_{p_i})$ is
\[
    f_{i,s}(j)=p_i^{-1/2}
        \sum_a u_i(a)(a/p_i)^s \e_{p_i}(\epsilon_i a j)
          \quad(j\in\F_{p_i}),\qquad f_{i,s}(\infty)=0 .
\]
It has norm at most one by Parseval and sum zero
since $p_i\nmid a$. For the other vector use $v_i$,
reverse the sign in the finite Fourier phase by
\eqref{eq:mob}, and conjugate for the inner product.
The added point at infinity contributes zero and so
does the pole of $M'$. Thus the conditional averages
give matrix coefficients, with a factor at most
$p_i/(p_i-1)$ for each prime from normalization.

More explicitly, on the sum-zero space use the action
$f(j)\mapsto f(g^{-1}\cdot j)$. This representation of
$\SL_2(\F_{p_i})$ is irreducible of dimension $p_i$.
The action is doubly transitive since the stabilizer
of infinity contains all translations. The commuting
algebra of the permutation representation therefore
has dimension two, of which one is accounted for by
the constants. Taking the tensor product gives an
irreducible representation $\pi$ for $l=p_1p_2$,
trivial on $-I$, of dimension $p_1p_2$. Multiplication
of $M'$ by the inverse of $|\vt|$ modulo $l$ does
not change its action. Each pair of tensor products
$f,h$ from the expansion is independent of $m,x_0$.
The scalar factors in the series have uniformly
summable upper bounds, so by the triangle inequality
in $\ell^2$ it suffices to prove \eqref{eq:pair}
with $|\langle\pi(M') f,h\rangle|$ in place of
$|W(m,x_0)|$.

Write $d=(m,\vt)$. Then $d$ divides every entry of $M'$.
Indeed $X_0/d,Y_0/d$ are congruent to
$(\vt/d)x_0,(\vt/d)\ov{x_0}\bmod m/d$, whence $d\mid t'$.
We have
\[
       \|M'/d\|\ll\cR/d,\qquad
       \det(M'/d)=(|\vt|/d)^2 .
\]
The projective action is unchanged. For fixed $d$ the
matrix $M'/d$ determines $m,X_0$ and hence leaves
at most $d$ possibilities for $x_0\bmod m$.
Apply Theorem~\ref{th:mat} with radius a sufficiently
large constant times $\cR/d$. The bound is
\[
    \pre\sum_{d\mid\vt} d(\cR/d)^2
            \left(L^{-2}+(\cR/d)^{-b_*}\right)
    \pre\cR^2 (L^{-2}+\cR^{-b_*})
\]
since $b_*\le1$.
\end{proof}

\begin{prop}\label{prop:A}
For $i=0$ in case $\frA$ let
$\cR=J U G^2 G_2$ with $J\gg1$ and $0<|\vt|\le\cR$.
For any $X_1\ge1$ giving these parameters,
\eqref{eq:first} holds with
\begin{equation}\label{eq:PA}
       P_1\pre 1+K/Q_*+
              J G^3G_2\left(L^{-2}+\cR^{-b_*}\right).
\end{equation}
The modulation $\xi$ is common to the family.
\end{prop}

\begin{proof}
The norm term follows from Lemma~\ref{lem:norms}
without a split into $F_*$ blocks. By homogeneity
divide $\nu$ by $\sqrt A$ for the proof, and
$E_0$ by $A^4$. We apply Lemma~\ref{lem:pair}
to the second line of \eqref{eq:dual}. We explain
the order of operations since the weights in that
lemma must be independent of the matrices being summed.

\subsect{Lifting before removing the congruences}
Use the notation of \eqref{eq:opendual} and set
\[
  u=|\delta'|,\qquad v=|\delta|,\qquad w=cg^2g_2 .
\]
Before removing any tests on the indices, lift
$x\bmod cq$ and its inverse to inverse units modulo
$[cq,wuvP]$, averaging uniformly over the lifts.
This is legitimate since $k,k'$ are integers on the
original support. Uniform measure on units projects to
uniform measure on units at any divisor, by the prime
power description. The prefactor $\ph(cq)/(cq)$
in front of the expectation is at most one.
On the lifted representatives we have the exact identity
\begin{equation}\label{eq:lifted}
 \frac{kx}{cq}=
   \sum_{i=1,2}\frac{\epsilon_i\vt a_{\iota(i)} x}{w u\ell_i}
     +\sum_{i=3,4}\frac{\epsilon_i\vt a_{\iota(i)} x}{w v\ell_i},
               \qquad \iota=(12)(34),
\end{equation}
where the signs are fixed by the orientation and the
signs of $\delta,\delta'$. The formula follows by
substitution of $\sigma d_0\vt B_1/(g_1g_2)$ for $k$.
It is valid as a rational identity even when this last
quantity is nonintegral. Use the same identity for $k'y$.

Now Fourier invert the smooth weights as in
\eqref{eq:shift} and insert \eqref{eq:char} in both
copies. For fixed Fourier parameters the phases from
\eqref{eq:lifted} are well defined modulo $wuvP$
without the divisibility conditions. Thus we can
project to this modulus. For the other phases, the
coefficient of $a_{\iota(i)}$ in $k$ for $i=1,2$ is
\[
                       \pm d_0\vt\delta(P/\ell_i)/(g_1g_2).
\]
In particular the real modulation involving $\xi,\eta_1$
in this pair is independent of $c,u$, and the same
holds for $k'$ with $-\xi,\eta_2$. In the second pair
the corresponding modulations are independent of $c,v$.
Here $K$ and the real parameters must be fixed before
taking the averages. The Fourier transforms that
depend on $c,u,v$ are bounded by a common integrable
majorant.

\subsect{A conditional expectation on each pair}
Condition on the projection $x_0\bmod wuv$. The four
components of the lift are independent. In fact write
$x=x_0+wuv j$ with $j\bmod P$. The unit condition
at each prime affects only that coordinate. For
$i=1,2$ the factor $v$ is a unit modulo $\ell_i$.
Thus the conditional expectation on this pair is
exactly of the form $W(wu,x_0\bmod wu)$ in
Lemma~\ref{lem:pair}, with the sequences obtained
by multiplying the original normalized sequences or
their conjugates by the real phases just described
and the additive characters in \eqref{eq:char}.
The other pair gives $W(wv,x_0\bmod wv)$ with its
own sequences. This applies also to primes dividing $c$.

\subsect{Averaging with fixed vectors}
Fix $g_j,d_0$, the four primes and the signs. Sum over
$c\asymp J$, $u,v\asymp U$. There are at most $O(G)$
slopes per triple. We may estimate for any selection
of a slope per triple, allowing this factor at the end.
The two Möbius sums cost $\pre1$. Apply Cauchy's
inequality between the pairs on the triples and on
the probability measures for $x_0$ and the characters.
In the first square only the marginal laws of the
two characters acting on the first pair remain.
For the two copies they are independent and uniform
modulo $F$ by \eqref{eq:char}, regardless of the
choice of slope. For the first square fix $v$, then the two characters.
All sequences are fixed for the average over $c,u$.
The projection of $x_0$ is uniform over units modulo $wu$.

Remove the remaining restrictions from this nonnegative
sum. For each $m=wu=cug^2g_2\asymp\cR$ there are
$\pre1$ factorizations for $c,u$. Since
$1/\ph(m)\pre1/\cR$, Lemma~\ref{lem:pair} gives
\[
  \frac1{JU}\sum_{c\asymp J,\ u\asymp U}
       \E^{*}_{x_0\bmod wu} |W(wu,x_0)|^2
  \pre \frac{\cR}{JU}(L^{-2}+\cR^{-b_*}).
\]
Average over the characters and sum over $v$.
In the second square hold $u$ fixed and sum over $c,v$.
Consequently the mean of the absolute product,
normalized by $J U^2$, is
$\pre G^2G_2(L^{-2}+\cR^{-b_*})$. This bound is
independent of the common modulation parameters.

Integrate the Fourier majorant and restore the
$O(G)$ slopes. There are $\pre G$ choices of
$g_0,g_1,g_2$ and $O(D_0 L^4)$ of $d_0$ and the primes.
The cost divided by $E_0/A^4=G D_0 U^2 L^4$ is
\[
  \pre \frac{G^2 D_0 L^4 J U^2}{G D_0 U^2 L^4}
              G^2G_2 (L^{-2}+\cR^{-b_*}),
\]
as asserted. Restoring the original norm completes
the proof.
\end{proof}

%% file: arbitrary.tex
\section{Length of the amplifier for arbitrary coefficients}\label{sec:arbitrary}

We finish Theorem~\ref{th:any}. Recall $L=4Y^{25/157}$.
By Proposition~\ref{prop:red} it suffices to prove
\begin{equation}\label{eq:targA}
        \frac{\cF}{A^2L^{10}}\pre(1+\cT)^{1/2}
                  \left(1+(Y^2/L^{10})^\theta\right).
\end{equation}
Indeed $6\cdot25/157<1$ and
$(6-10\theta)25/157=1-2\theta$.
Use \eqref{eq:Xb} throughout, with $B_0=B_1^*=1$
and no partition by $F_*$. We have
\[
 P_{\rm reg}\pre(1+\cT)D_0p,\qquad
 \frac{S C_*^2}{H_* X_2 J}\ll
    \frac{N^2}{L^8}\frac{p^4 D_0^2 G_1 L^i}{G_2 J}.
\]
The first follows from \eqref{eq:kq}, the second from
\eqref{eq:ratio}. As before we may increase $H$ to $H_*$
in each of the products of powers.

\subsect{Basic choice and coincidences}
Use the basic choice when $i\ge1$. The regular term for
all $i$ and the exceptional term without the quotient
when $P_1\pre P_{\rm reg}\mathfrak m_i$ are admissible
by \eqref{eq:pref}, since
$\sqrt{\mathfrak m_1}\ll\sqrt{GpD_0}$ and
$\sqrt{\mathfrak m_2}\ll L$. For the term with
the quotient and the same bound on $P_1$, divide by
$(1+\cT)^{1/2}(Y^2/L^{10})^\theta$. The result is
\begin{equation}\label{eq:baseA}
 \pre G^{-1+\theta} G_2^{-1/2-\theta}
 D_0^{-1/2+2\theta} p^{-3/2+4\theta}
            (L^2/J)^\theta\sqrt{\mathfrak m_i}\,L^{-i+i\theta}.
\end{equation}
For $i=1$ use $D_0\pre L$ to absorb $D_0^{2\theta}$
after the bound on $\sqrt{\mathfrak m_1}$. With
$J\gg1$ we get $\pre L^{-1+5\theta}$.
For $i=2$ the bound is $\pre L^{-1+4\theta}$.

\subsect{Four distinct primes}
Set
\[
   J_0=\frac{L^2}{G^3G_2},\qquad
   \cR_0=J_0 U G^2 G_2
                      \asymp\frac{L^3}{G^2 pD_0}.
\]
In the part of \eqref{eq:baseA} with $i=0$, if
$J\gg J_0$ the expression is
\begin{equation}\label{eq:safe}
        \pre G^{-1+4\theta}G_2^{-1/2}
                      D_0^{-1/2+2\theta}p^{-3/2+4\theta}\pre1 .
\end{equation}
Thus for $J_0\le1$ or $K/Q_*\ge J_0$ use the basic
choice. If $\cR_0<|\vt|$ we can also use that choice.
In fact, since $|\vt|\le Y^{1/3}\ll L^{157/75}$,
$G^2pD_0\gg L^{68/75}$. We can retain
$(G^2pD_0)^{-1/2+2\theta}$ in \eqref{eq:baseA},
which absorbs $L^{2\theta}$ because
$(68/75)(1/2-2\theta)>2\theta$.

It remains to consider $J=J_0>1$,
$\cR_0\ge|\vt|$ and $X_1=J_0Q_*/K>1$.
Proposition~\ref{prop:A} gives
\[
                 P_1\pre P_{\rm reg}+L^2\cR_0^{-b_*}.
\]
The first term uses \eqref{eq:safe}. For the second,
without the quotient from \eqref{eq:trace}, the bound
in our normalization is
\[
   \pre\frac{L\cR_0^{-b_*/2}}{G\sqrt{G_2}D_0p^2}
   \asymp L^{-1/2+3\theta}G^{-2\theta}G_2^{-1/2}
                         D_0^{-1/2-\theta}p^{-3/2-\theta}\pre1 .
\]
For the part with the quotient, multiply the last
expression by
\[
          \left(\frac{Y^2}{L^{10}}\right)^\theta
                     (p^4D_0^2G^4)^\theta .
\]
This covers the quotient by $G_1\ll G$ and the value of
$J_0$. After extracting $(Y^2/L^{10})^\theta$ we have
\[
      \pre L^{-1/2+3\theta}G^{2\theta}G_2^{-1/2}
                       D_0^{-1/2+\theta}p^{-3/2+3\theta}.
\]
Here it matters that $L^2\cR_0^{-b_*}$ was additive,
so no factor $\sqrt{D_0p}$ from $P_{\rm reg}$ is
needed. Since $J_0>1$ implies $G\le L^{2/3}$,
the exponent of $L$ is at most
$-1/2+13\theta/3=-5/192$. This proves \eqref{eq:targA}
and Theorem~\ref{th:any}.

%% file: short.tex
\section{Two moduli and a short factor}\label{sec:short}

We return to the notation of Section~\ref{sec:ranges}.
We prove the short case of Theorem~\ref{th:conv}. We
give the dispersion reduction, following
\cite[\S\S6--8]{FRunbalanced} and
\cite[\S5.2]{PascadiFractions}, to keep track of the
interval in the frequency. An acceptable error in a sum of scale
$U$ is one bounded by $U\cL^{-D}$ for any prescribed
$D$, on choosing the auxiliary parameters accordingly.
We may spend fixed powers of $\cL$ on such errors.

\subsect{The size of the representative}
We explain how we obtain a fixed exponent $\eta_0$ in
both parts of the theorem. Take $1\le |a_0|\le x^{1/10}$
to start with. The only estimates that will require a
smaller exponent are estimates with a power saving for
certain nonzero frequencies. There we first assume
\begin{equation}\label{eq:subpower}
         |a_0|,\quad E,\quad Q_+/Q\le x^{o(1)},
            \qquad \xi=\min(1,\sigma)/8000 .
\end{equation}
Here $E\ge1$ is a cutoff on common factors, which may
be chosen differently in the two proofs. In the short
range impose also $E<N$, as holds for every fixed
power of $\cL$ once $x$ is sufficiently large.
For these frequencies we prove bounds of size
$x^{-\xi/2+o(1)}$ relative to the indicated scales.
The bounds hold on every family satisfying
\eqref{eq:subpower}, with the other size conditions
of the theorem. They use only the divisor bounds on
the coefficients.

It follows that for some $0<\eta_0<1/10$ the same
relative bounds with $x^{-\xi/3}$ hold for all large
$x$ when all three parameters are at most $x^{\eta_0}$.
Otherwise for each large integer $j$ choose a violating
example with all three at most $x^{1/j}$ and $x$ tending
to infinity. This contradicts the preceding bounds.
Use the smaller exponent for the two proofs. The actual
choices of $E,Q_+/Q$ at the nonzero frequencies are
always subpower, even when they depend on the desired
logarithmic saving. The smooth majorants are fixed once
and for all. In particular $\eta_0$ is independent of
that saving.

\subsect{Small conductors and small moduli}
If $Q\le\sqrt x\,\cL^{-J}$ for a sufficiently large $J$,
expand the discrepancy in nonprincipal characters. For
$q=fj$ and primitive conductor $f\sim U$, insert
coprimality to $j$ in both sums. For fixed $j$, use
Cauchy's inequality, $1/\ph(fj)\ll\cL/(Uj)$ and the
multiplicative large sieve \cite[Theorem~7.13]{IK}.
After summing in $j$, this costs
\[
   \ll \cL^{O_k(1)}
       (x/U+\sqrt x\,U+\sqrt{xM}+\sqrt{xN}).
\]
Here and below we use the elementary divisor moment
bounds, for example $\sum_{n\le u}\tau_k(n)^b\ll
u(\log(2u))^{O_{k,b}(1)}$ for fixed $b\ge1$.
Both $M$ and $N$ grow faster than any power of $\cL$.
Use the estimate for $U$ above a sufficiently high power
of $\cL$ and take $J$ large enough. For smaller $f>1$
sum \eqref{eq:SW} with $r=f,s=j$ against the primitive
character. The main term vanishes and
$\sum_{j\le 2Q}\tau_{k_0}(j)/j\ll\cL^{k_0}$.
As $\log N\gg\cL^\sigma$, this suffices.

\subsect{The mean over a period}
Henceforth $Q_+/Q\le\cL^J$. By \eqref{eq:short},
$N\le x^{1/22}$ and $Q\le x^{6/11}$. In particular
$Q\le Mx^{-1/3}$ for large $x$. Put
\[
  f_{q,n}(m)=\indc{m\equiv a_0\ov n\bmod q}
                    -\frac{\indc{(m,q)=1}}{\ph(q)}
          \qquad ((q,a_0n)=1).
\]
Let $\psi$ be a fixed nonnegative smooth function supported
in $[1/2,3]$ majorizing $\ind_{[1,2]}$. Choose coefficients
$|c_q|\le1$ to realize the sum of absolute values. By
Cauchy's inequality it suffices to show that
\begin{equation}\label{eq:shortsq}
  \sum_m\psi(m/M)
     \left|\sum_{\substack{q\sim Q,\, n\sim N\\(q,a_0n)=1}}
                        c_q\beta_n f_{q,n}(m)\right|^2
\end{equation}
is an acceptable error at scale $MN^2$.

Write $\delta=(q_1,q_2)$, $\ell=[q_1,q_2]$. Over one period
the mean of $f_{q_1,n_1} f_{q_2,n_2}$ is
\begin{equation}\label{eq:cov}
   \frac1\ell\left(\indc{n_1\equiv n_2\bmod\delta}
                         -\frac1{\ph(\delta)}\right).
\end{equation}
Indeed, each unit modulo $\delta$ lifts to $\ph(q_i)/\ph(\delta)$
units modulo $q_i$. For the two mixed products and the
product of the two averages we may replace the sum in $m$
by $M\widehat\psi(0)$ times the respective mean. For each
mixed product the error is $O(\tau(q_i)/\ph(q_i))$ if $q_i$
carries the average, by inclusion-exclusion and summation
on one progression with error $O(1)$. For the last product
it is $O(\tau(\ell)/(\ph(q_1)\ph(q_2)))$. These errors
total $\ll QN^2\cL^{O_k(1)}$.

To sum \eqref{eq:cov}, take $E=\cL^b$ for a large fixed
$b$. For $\delta\le E$ sum in $n_1$ by \eqref{eq:SW}
with $r=\delta,s=q_1$. The loss from the sum of
$\tau_{k_0}(q_1)/\ell$ is at most $E\cL^{O(1)}$.
For larger $\delta$, use
\[
  \sum_{\substack{q_i\sim Q\\(q_1,q_2)=\delta}}
       \frac1\ell\ll\frac1\delta,\qquad
  \#\{n_i\sim N:n_1\equiv n_2\bmod\delta\}
                \ll N^2/\delta+N .
\]
Thus the mass with both coefficients removed, taking
the sum of the two positive kernels in \eqref{eq:cov},
is $\ll N^2/E+N\cL$ for $\delta>E$.
Here $\sum_{\delta>E}1/(\delta\ph(\delta))\ll1/E$.
Cauchy's inequality restores the coefficients, since
even with the congruence omitted the mass with squared
coefficients is $\ll N^2\cL^{O_k(1)}$. This gives the
required error after multiplication by $M\widehat\psi(0)$.

\subsect{Small common factors}
It remains to subtract the mean from the product of the
two congruence indicators. Write as in
\cite[(26)]{FRunbalanced}
\[
 \begin{array}{lll}
  d=(n_1,n_2),& n_1=dd_1u,& n_2=dv,\\
  \delta=(q_1,q_2),& q_1=\delta\delta_1 k_1,&
                       q_2=\delta\delta_2 k_2.
 \end{array}
\]
Here $d_1$ is the part of $n_1/d$ supported on primes
of $d$, and $\delta_i$ the part of $q_i/\delta$ supported
on primes of $\delta$. We can impose
\begin{equation}\label{eq:common}
             \max(d,d_1,\delta,\delta_1,\delta_2)\le E.
\end{equation}
We justify this truncation separately on the count and
the mean. Recall that for squarefull integers $s$
(those divisible by $p^2$ for every $p\mid s$)
\[
 \sum_{\substack{s>E\\s\ \text{squarefull}}}
           \frac{\tau(s)}s\ll E^{-1/3}.
\]
This follows by convergence at exponent $2/3$, using
$s=b_1^2 b_2^3$.

For the count, first project onto triples $(m,n_1,n_2)$.
The multiplicity is bounded by
$\tau(|mn_1-a_0|)\tau(|mn_2-a_0|)$. Its product with
$|\beta_{n_1}\beta_{n_2}|$ has second moment
$\ll MN^2\cL^{O_k(1)}$, by H\"older and the divisor
moment bounds, grouping $mn_i$ by product. The condition
$d>E$ leaves $O(MN^2/E)$ triples. For $d_1>E$, $n_1$
has a squarefull divisor $s>E$. For $\delta_i>E$,
$q_i$ has such a divisor and $mn_i\equiv a_0\bmod s$.
We have $s\le2Q<M$ in the latter case, so at most
$O(M/s)$ values of $m$ for fixed $n_i$. In either case
we get $O(MN^2 E^{-1/3})$ triples. Finally $\delta>E$
either leaves $n_1=n_2$ or gives $\delta\le N$,
$\delta\mid n_1-n_2$ and $mn_1\equiv a_0\bmod\delta$.
This costs $O(MN+MN^2/E)$ triples. Apply Cauchy's
inequality to each bound.

For the mean, the large $\delta$ estimate above applies.
The conditions on $d,d_1$ are treated by the same counts
of pairs, using $\sum_{q_i\sim Q}1/\ell\ll\cL$.
For $\delta_i>E$ use $\sum_{q_2\sim Q}(q_1,q_2)\ll
Q\tau(q_1)$ and its symmetric version. Summing
$\tau(q_i)/Q$ over $q_i$ with a squarefull divisor
$s>E$ costs $\ll\cL E^{-1/3}$. Thus \eqref{eq:common}
is permissible for sufficiently large $b$.

\subsect{Keeping the frequency interval}
Suppose $n_1\equiv n_2\bmod\delta$. Write
$\gamma=\delta\delta_1\delta_2$, $t_0=\gamma dd_1$.
The moduli $\gamma,k_1,k_2$ are pairwise coprime and
$\ell=\gamma k_1k_2$. Let $b_0\bmod\gamma$ be determined
by $b_0 n_i\equiv1\bmod\delta\delta_i$ for $i=1,2$.
If $m_0\bmod\ell$ solves both congruences, reciprocity gives
\begin{align}
 \frac{m_0}{\ell}
 &\equiv a_0\left(
  \frac{b_0\ov{k_1 k_2}}{\gamma}
      +\frac{\ov{t_0 u k_2}}{k_1}
      +\frac{\ov{\gamma d v k_1}}{k_2}\right)\notag\\
 &\equiv a_0\left(
 \frac{b_0\ov{k_1 k_2}}{\gamma}
  -\frac{\ov{u k_1 k_2}}{t_0}
  +\frac1{t_0 u k_1 k_2}
  +(d_1u-v)\frac{\ov{t_0 v k_1}}{u k_2}\right)
                                              \pmod 1 .\label{eq:shortcrt}
\end{align}
For the second line, first invert the middle fraction by
reciprocity and split the new denominator into $t_0$ and
$uk_2$. This gives the phase of
\cite[(47)--(48)]{FRunbalanced}, with the rational terms
retained. Inverses with denominator one contribute zero.

From here until the end of the nonzero frequency
estimate we use \eqref{eq:subpower}. The five common
factors are restricted by \eqref{eq:common}, with
any $E<N$ satisfying \eqref{eq:subpower}. In the notation
of \eqref{eq:K} put
\[
  Y=NQ,\quad T_0=N,\quad H=Q_+^2 N/x,\quad
          A=H x^\xi,\qquad L=NHx^{2\xi}.
\]
In each compatible class the count less its mean equals
\[
   \frac M\ell \sum_{0<|h|\le A}
       \widehat\psi(hM/\ell)\e(hm_0/\ell)+O(x^{-10})
\]
by Poisson summation and rapid decay, since $A M/\ell\gg x^\xi$.
The transform uses the sign $-$ in the exponential.
Fix the five small factors and $u,v$. Fix also $k_i\bmod t_0$.
There are at most $N^2x^{o(1)}$ choices in all.
The first two terms in parentheses on the second line of
\eqref{eq:shortcrt} give a rational phase in $h$ with
denominator dividing $t_0$. The real correction
$a_0h/(t_0 u k_1 k_2)$ is $\ll x^{-1+\xi+o(1)}$.
On dyads in $|h|,k_1,k_2$, apply partial summation to
this last smooth phase, the transform and $Q^2/\ell$.
All the mixed derivatives in rescaled variables are
$\ll x^{o(1)}$ by rapid decay. It suffices to bound
sums on subintervals in each variable, keeping the
rational phase in $h$. Either sign of $h$ is allowed.

For the last fraction put
\[
 C=t_0v,\qquad B=u,\qquad m'=Ck_1,\qquad n'=Bk_2,\qquad
                  \vt=\pm a_0(d_1u-v).
\]
The remaining conditions on $k_1,k_2$ are separate
restrictions and $(m',n')=1$, as in
\cite[(5.10)]{DRZ}. Indeed $(k_1,u)=(k_2,t_0v)=1$
follow from the original unit conditions and the
decompositions, as does $(t_0v,u)=1$. Thus the joint
condition just enforces $(k_1,k_2)=1$. We have
$d_1u\ne v$ as $d\le E<N$. Also $(d_1u,v)=1$ gives
\[
           (BC,\vt)\le |a_0|^2t_0\le x^{o(1)},\qquad |\vt|\ll x^{o(1)}N .
\]
The two new lengths are $\as Y$, the steps $\as T_0$,
and we can take $Z=Y$ by subdivision into at most
$x^{o(1)}$ intervals. The norm on $m'$ is $\ll\sqrt Q$.
All support and multiplier requirements in
Theorem~\ref{th:interval} hold, since $H\ge N$.

To check the remaining size conditions, use
$NQ_+\le x^{6/11-\sigma}$, which gives $L\ll Y^{1/6}$
by the choice of $\xi$. With the powers of $x^\xi$
removed, the two left sides of \eqref{eq:Wcond},
\eqref{eq:Icond} divided by $(NQ_+)^{25}$ are
\[
      \frac{Q_+^{317}N^{268}}{x^{171}},\qquad
      \left(\frac{Q_+^{550}N^{571}}{x^{300}}\right)^{1/2}.
\]
The margin absorbs the powers of $x^\xi$ and the
losses $x^{o(1)}$ since $Q_+/Q\le x^{o(1)}$.
Consequently the sum for each choice above, before the
factor $M/Q^2$, is
\[
    \ll x^{o(1)}Y Q\sqrt{\frac{A}{NL}}
                 = x^{-\xi/2+o(1)}Q^2.
\]
Summing over the choices and restoring the prefactor gives
$\ll x^{-\xi/2+o(1)}MN^2$. By the argument following
\eqref{eq:subpower} this gives the required error in
\eqref{eq:shortsq}.

\subsect{A different truncation for each $q$}
This argument applies to both ranges and to
Corollary~\ref{cor:uniform}. Assume \eqref{eq:SW} on
subintervals. Put $V=\max(M,N)$ and $h=\cL^{-b}$
for a sufficiently large $b$ depending on the saving
desired. Given cutoffs $x\le y_q\le4x$, convolve
$\ind_{[-1,\log(y_q/x)]}$ with a smooth nonnegative
function of mass one rescaled to $[-h,h]$. Use this
convolution at $\log(mn/x)$ in place of
$\indc{mn\le y_q}$. The error is supported on
$|\log(mn/y_q)|\le h$.

Use the positive weight
$w_q(m,n)=\indc{mn\equiv a_0\bmod q}+\indc{(mn,q)=1}/\ph(q)$.
Fix $q$ and the shorter variable. At the boundary
the longer variable lies in an interval of
length $O(hV)$. Thus its total weight is
$O(1+hV/q+(1+hV)/\ph(q))$ since the congruence selects at
most one class. Summing gives $O(x(h+Q/V))$, uniformly in the
choices of $y_q$. On the whole dyads
\[
 \sum_{q,m,n}w_q(m,n)|\alpha_m\beta_n|^2
   \ll \sum_{x<z\le 4x}\tau(z)\tau_k(z)^4(1+\tau(|z-a_0|))
   \ll x\cL^{O_k(1)}.
\]
Cauchy's inequality gives an error
$\ll x\cL^{O_k(1)}(\sqrt h+\sqrt{Q/V})$. This suffices
since $V=N$ in the long range and $Q/V$ is small by a
power of $x$ in the short range and the application
of Fouvry's theorem.

The Fourier transform of the convolution is bounded
uniformly in $y_q$ by
\[
             \ll_j (1+|\tau|)^{-1}(1+h|\tau|)^{-j}
\]
for each fixed $j$. By the same elementary estimates we
can drop $|\tau|>h^{-2}$ with acceptable error.
For fixed $\tau$ multiply the two sequences by
$\e(\tau\log(m/M))$ and $\e(\tau\log(n/N))$.
The new coefficients still satisfy the hypotheses for
the untruncated sum. Indeed partial summation to obtain
\eqref{eq:SW} costs $O(1+h^{-2})$, absorbed by increasing
the initial logarithmic saving since
$\log N\gg(\log x)^\sigma$ in the short case, and
$\log N\asymp\log x$ in the other cases.
Integrating the common majorant costs
$O_b(1+\log\cL)$. Thus one extra power of $\cL$
suffices, including on the term with $\sqrt{Q/N}$ in
\eqref{eq:clong}. This leaves its logarithmic exponent
independent of the requested saving.

%% file: long.tex
\section{One modulus and a longer factor}\label{sec:long}

We now prove the second assertion of Theorem~\ref{th:conv}.
In this range $Q_+\le N$. By the small
modulus argument in Section~\ref{sec:short}, we can
assume $Q\ge\sqrt x\,\cL^{-J}$, for some fixed $J$.
Either inequality of \eqref{eq:long} gives $N\le x^{6/11}$
on using $Q_+\le N$. Thus $M\ge x^{5/11}$.
We use the dispersion argument of \cite{FRbalance},
including the treatment of the mixed term, and the
localization of \cite{WrightII,DRZ}. We give the
details that allow us to change the exponents and the
class of numerator weights. We use the value of $\xi$
in \eqref{eq:subpower}.

\subsect{Removing the means}
Use the same $\psi$ as before and put
\[
  R=N/Q,\qquad H=Q/M,\qquad A=Hx^\xi,\qquad
                   \cU=MN^2/Q.
\]
By Cauchy's inequality in $m,q$ the square of the
left side of \eqref{eq:clong} costs at most
$MQ\cL^{O_k(1)}$ times
\begin{equation}\label{eq:longsq}
   \sum_{(q,a_0)=1}\psi(q/Q)
   \sum_m\psi(m/M)
       \left|\sum_{\substack{n\sim N\\(n,q)=1}}
                        \beta_n f_{q,n}(m)\right|^2 .
\end{equation}
Thus we may allow $MN\cL^{O_k(1)}=\cU\cL^{O_k(1)}Q/N$
in addition to an acceptable error at scale $\cU$.
The mean over a period, multiplied by $M\widehat\psi(0)$,
is bounded after summing in the other variables by
\[
 \ll\frac M Q\sum_{Q/2\le q\le3Q}\frac1{\ph(q)}
   \sum_{\substack{\chi\bmod q\\ \chi\ne\chi_0}}
                    \left|\sum_{n\sim N}\beta_n\chi(n)\right|^2,
\]
by \eqref{eq:cov} and orthogonality. For primitive
conductor $f\sim U$, $q=fj$, use the multiplicative
large sieve for fixed $j$, inserting $(n,j)=1$.
After summing in $j$, the contribution without $M/Q$
is $\ll\cL^{O_k(1)}(N^2/U+NU)$. Summing the term
$NU$ and restoring $M/Q$ costs $O(MN\cL^{O_k(1)})$.
The term $N^2/U$ is acceptable above a sufficiently high
power of $\cL$. For smaller conductors \eqref{eq:SW}
applies as before, using now the second moment of
$\tau_{k_0}(j)$ with weight $1/j$.

The error for the product of the two averages is
$\ll x^{o(1)} N^2/Q$ by inclusion-exclusion. For the
nonzero frequencies of the mixed terms we first work
under \eqref{eq:subpower}. The factor $\indc{(m,q)=1}$ is automatic in the
selected class. Subtract the mean by Poisson summation in
$m$, again with $0<|h|\le A$ up to negligible tails.
For fixed $h,n_1,n_2$ we have to sum
\[
  \frac M{Q^2}\sum_{(q,a_0 n_1 n_2)=1}
       \frac{q}{\ph(q)}\,W_h(q)
                            \e(a_0h\ov{n_1}/q),
 \qquad W_h(q)=\psi(q/Q)(Q/q)^2\widehat\psi(hM/q).
\]
Use reciprocity, absorbing $\e(a_0h/(n_1q))$ in $W_h$.
The new weight has bounded supremum and total variation.
Expand $q/\ph(q)=\sum_{s\mid q}\mu^2(s)/\ph(s)$ and
detect coprimality with $a_0n_2$ by M\"obius inversion.
On multiples of a fixed integer $b$ prime to $n_1$, the
remaining exponential is $\e_{n_1}(-a_0h\ov b\,\ov{q/b})$.
Completion and the Weil bound give
$\ll x^{o(1)}\sqrt{N(a_0h,n_1)}$ for this sum with its weight,
since $Q\le N$. The absolute sum of the expansion
coefficients is $\ll x^{o(1)}$. Using
$(a_0h,n_1)\le|a_0|(h,n_1)$ and
$\sum_{h\le A}(h,n_1)^{1/2}\le A\tau(n_1)$, the total for
the two mixed terms is
\[
        \ll x^{o(1)} M Q^{-2} N^2 A\sqrt N
        =x^{\xi+o(1)}\cU \sqrt N/M ,
\]
which is $\ll\cU x^{-\xi/2}$ by $N\le x^{6/11}$.
This suffices by the observation after \eqref{eq:subpower}.

\subsect{Changing variables in the two congruences}
For the product of the congruence indicators put
\[
  d=(n_1,n_2),\qquad n_1=dd_1u,\qquad n_2=dv,\qquad
  t_0=dd_1,\qquad d_1\mid d^\infty,\quad(u,d)=1 .
\]
The notation $d_1\mid d^\infty$ means that all its prime
factors divide $d$. Take $E=x^{o(1)}$ growing faster
than every fixed power of $\cL$ and of the largest
$\tau_{2k+2}(n)$ for $n\le x^3$. Such a choice follows
from the divisor bound. For example take
\[
  \log E=\left(\log x\ \log\big(\cL
                  \max_{n\le x^3}\tau_{2k+2}(n)\big)\right)^{1/2}.
\]
First separate $n_1=n_2$. In the count this costs
\[
  \ll\sum_{m\asymp M,\,n\sim N}
                |\beta_n|^2\tau(|mn-a_0|)
       \ll MN\cL^{O_k(1)},
\]
by grouping by product and using Cauchy's inequality.
In the mean use $\sum_{q\asymp Q}M/q\ll M$ for the
same bound. These estimates, like the divisor moment
estimates in Section~\ref{sec:short}, hold throughout
$1\le|a_0|\le x^{1/10}$ since $mn\asymp x$.

Now impose $d,d_1\le E$ before Poisson summation.
Indeed $(q,d)=1$ and $n_2\equiv n_1\bmod q$.
For given $m,n_1$ there are at most
$\tau(|mn_1-a_0|)$ choices of $q$, then $O(N/(dQ))$
choices of $n_2$ for given $d\mid n_1$. Here we use
$n_2-n_1\ne0$, a multiple of $dq$, even when $N/(dQ)$
is small. For $d>E$ the cost is at most
$\cU E^{-1+o(1)}$.
For $d_1>E$, $n_1$ has a squarefull divisor $>E$, leaving
$O(NE^{-1/3})$ possibilities. Use $O(N/Q)$ for $n_2$.
The bounds also hold for the mean by using
$\sum_{q\asymp Q}M/q\ll M$ in place of the counts
in $m,q$ for given $n_1$. All these costs are acceptable.

For the rest of the nonzero frequency estimate we
again work under \eqref{eq:subpower}, allowing any $E$
there as the cutoff on $d,d_1$ after removing the diagonal.
Now Poisson summation in $m$ leaves $0<|h|\le A$.
We have
\[
       q=(d_1u-v)/r,\qquad 1\le |r|\le 2R/d,\qquad
       (d_1u,v)=1,\quad (t_0u,q)=1,\quad(q,a_0)=1 .
\]
Here $d$ divides $(n_1-n_2)/q$. In particular $(v,u)=1$,
and the conditions ensure $(n_2,q)=1$. By reciprocity,
as in \cite[(5.17)]{DRZ},
\begin{equation}\label{eq:longcrt}
   \frac{a_0h\ov{t_0u}}q\equiv
      -\frac{a_0h\ov{uq}}{t_0}
       +\frac{a_0hr\ov{t_0v}}u
       +\frac{a_0h}{t_0u q}\pmod 1.
\end{equation}
Indeed $rq\equiv-v\bmod u$. Fix $u\bmod t_0$
and $q\bmod t_0|a_0|$, say $q\equiv q_0$ with
$(q_0,t_0 a_0)=1$. This costs $x^{o(1)}$. We have
a rational phase in $h$ of denominator $t_0$ in the first
term. Detect
\[
             d_1u-v\equiv r q_0\bmod |r|t_0|a_0|
\]
by the normalized sum of additive characters. This
separates into coefficients in $u,v$ and preserves the
frequency interval, even if $(r,t_0)>1$. We retain
$(t_0v,u)=1$, $(d_1,v)=1$ and the prescribed class of
$u$. Conversely these and the detected congruence
ensure all the unit conditions for positive $q$.

\subsect{Localizing before partial summation}
For fixed $d,d_1,r$ and classes, cut $t_0u,dv$ into
intervals of length $d|r|Q$, shortening at the ends.
Only $O(N/(d|r|Q))$ pairs contribute, since
$|t_0u-dv|\le3d|r|Q$ and $d|r|Q\le2N$. Extract $M/Q$.
On a dyad in $|h|$ the remaining smooth weight is
\[
    \psi(q/Q)\frac Qq\widehat\psi(hM/q)
                           \e(a_0 h/(t_0u q)).
\]
It has bounded mixed derivatives after rescaling the
three intervals to unit length. Indeed $q/Q$ is affine
with bounded derivatives on these scales, the transform
decays rapidly with its derivatives, and
$|a_0 h/(t_0u q)|\ll x^{-1+\xi+o(1)}$. The weight
extends by zero through $q=0$. Partial summation thus
gives subintervals in each variable, as in
\cite[\S4]{WrightII} and \cite[pp.~52--53]{DRZ}.
For each sign put
\[
   m'=t_0v,\qquad n'=u,\qquad \vt=\pm a_0 r,\qquad
   B=C=T_0=1,\quad Y=N,\quad L=R^2H x^{2\xi}.
\]
The two lengths are $\as Y$ and the support intervals
have length $\ll x^{o(1)}|r|Q$. The latter quantity
without the loss exceeds $Y^{2/3}$, and for $n'$ we
can take $Z=|r|Q$. The norm on $m'$ is at most
$x^{o(1)}\sqrt{|r|Q}$. The original coefficients can
be normalized at a further cost of $x^{o(1)}$.

To check Theorem~\ref{th:interval}, note
$|\vt|\le x^{o(1)}R$, $R\ge1$, $H\ge x^{-o(1)}$
by $N\ge\sqrt x$. Thus $A\ge1$, $4A\le L$,
$L\ge Y^\xi$ and \eqref{eq:mult} holds for large $x$. With the powers of $x^\xi$
removed we have
\[
  \frac{R^{286}H^{171}}{N^{25}}=
             \frac{N^{432}}{Q^{115}x^{171}},\qquad
  \frac{R^{328}H^{150}}{N^{25}}=
             \frac{N^{453}}{Q^{178}x^{150}}.
\]
These correspond to \eqref{eq:Wcond}, \eqref{eq:Icond},
with losses $x^{o(1)}$ from $Q_+/Q$.
For $L\ll Y^{1/6}$ the needed ratio before $x^{12\xi}$
is $N^{17}/(Q^6x^6)$. Under the first condition of
\eqref{eq:long}, its $432$nd power is at most
$x^{315-17\sigma+o(1)} Q^{-637}$,
which suffices since $Q\ge x^{1/2-o(1)}$.
Under the second use $(R^2H)^{150}\le R^{328}H^{150}
\le N^{25} x^{-\sigma+o(1)}$.

Each pair of intervals therefore costs at most
$x^{o(1)}N |r| Q\sqrt{A/L}$. On summing over the pairs,
then over $r$ and the other parameters, the cost including
the prefactor is at most
\[
        x^{o(1)}\frac M Q N^2 R\sqrt{A/L}
                  =x^{-\xi/2+o(1)}\cU .
\]
Apply the argument after \eqref{eq:subpower} to these
frequencies. This completes the proof of Theorem~\ref{th:conv}.

%% file: twist.tex
\section{The shifted moment}\label{sec:twist}

We prove Theorem~\ref{th:moment}. Our reduction follows
Bettin, Chandee and Radziwi\l\l\ \cite[\S3]{BCR}, Pratt
and Robles \cite[\S3]{PR} and the proof of
\cite[Theorem~5.1]{PascadiFractions}. We include a way
to combine the zero frequency with the diagonal by a
second Poisson summation. It permits the same Gaussian
for all shifts, including the point $\alpha+\beta=0$.

\subsect{Two terms of the approximate functional equation}
Write $z=\alpha+\beta$, $S=t/(2\pi)$, and
\[
  W(x)=\frac1{2\pi\ii}\int_{(1)} e^{s^2}x^{-s}\frac{\dd s}s.
\]
Thus $W(x)+W(1/x)=1$, and $W$ and all its logarithmic
derivatives decay rapidly at infinity. Uniformly on the
support of $w(t/T)$ the product of zeta functions equals
\[
   \cB_{\alpha,\beta}(t)+S^{-z}\cB_{-\beta,-\alpha}(t)
                                 +O_\eps(T^{-1/2+\eps}),
 \qquad
   \cB_{\alpha,\beta}(t)=
    \sum_{k,l\ge1}\frac{(l/k)^{\ii t}}{k^{1/2+\alpha}l^{1/2+\beta}}
                                                    W(kl/S).
\]
For clarity, integrate the product of the completed
functions $\pi^{-s/2}\Gamma(s/2)\zeta(s)$ at the two
arguments shifted by a common $s$, against $e^{s^2}/s$
on $\Re s=1/2+\eps$, dividing by the original archimedean
factors. Shift to $-1/2-\eps$ and use the functional
equations and $s\mapsto-s$. Poles at heights near $\pm t$
are negligible by the Gaussian. On the right line,
$|\Im s|\le(\log T)^2$, the ratios of the archimedean
factors are $S^s$ and $S^{s-z}$, respectively, with
relative errors $O((1+|s|)^2/T)$ by Stirling's formula.
The tails are negligible. Absolute convergence on the
right line gives the stated error. This also specifies
the order of the indices in both sums, cf.\
\cite[(2.1)--(2.4)]{PR}. The integrated error against
$|P_Y|^2 w(t/T)$ is $\ll T^{1/2+o(1)}$, since $Y\le T^{0.55}$. Indeed,
bound $|w|$ by a fixed smooth nonnegative majorant
with compact support, then integrate by parts for
distinct indices of the polynomial.

Fix indices $m=du,n=dv$, $(u,v)=1$, for
$c_m\ov{c_n}$. Put $R=S/(uv)$ here. In the first sum
the oscillation is $(vl/(uk))^{\ii t}$. On the diagonal
$uk=vl$, put $k=vj,l=uj$. After extracting
\begin{equation}\label{eq:outerz}
       \frac{c_{du}\ov{c_{dv}}}{d uv}\,v^{-\alpha}u^{-\beta}
\end{equation}
the sum inside the $t$ integral is
\[
              \cD_z(R)=\sum_{j\ge1}j^{-1-z}W(j^2/R).
\]
With the same factor extracted, the diagonal from
the second sum is $R^{-z}\cD_{-z}(R)$.

\subsect{The off-diagonal and its approximation}
Put $\Delta=uk-vl\ne0$, $y=l/u$. Then
$l\equiv-\Delta\ov v\bmod u$. In the first sum, after
extracting \eqref{eq:outerz}, the summand is
\[
   y^{-1-z}\left(1+\frac{\Delta}{vl}\right)^{-1/2-\alpha-\ii t}
          W\left(\frac{y^2}{R}\left(1+\frac{\Delta}{vl}\right)\right).
\]
Replace it by
\begin{equation}\label{eq:approxz}
             y^{-1-z}\e(-\Delta R/y) W(y^2/R)
\end{equation}
and sum over all $l>0$ in that class. We record an
absolute error estimate to justify this replacement.

Let $u\asymp U$, $v\asymp V$, $y\asymp K$ in dyads,
and take an arbitrarily small fixed $\eps>0$.
In the original sum, $kl\le T^{1+\eps}$ and
$|\log(uk/(vl))|\le T^{-1+\eps}$ suffice by rapid decay
and integrations by parts in $t$. In \eqref{eq:approxz}
use the same arguments with $uv y^2$ and $|\Delta|/(vl)$.
Outside these restrictions tails of any prescribed
negative power of $T$ are available, also after summing
in $\Delta$ in the second expression, by retaining
arbitrarily many powers of $(1+T|\Delta|/(vl))^{-1}$.
Thus in both sums it suffices to take
\[
   1\le|\Delta|\ll T^{-1+\eps}UVK,\qquad
        K\ll T^\eps \sqrt{T/(UV)}.
\]
Use these last two restrictions in both sums, with
the same absolute constants large enough to include
the preceding ranges. They imply $K\ll T^{3\eps}$,
$|\Delta|/(vl)\ll T^{-1+\eps}$ and $uk=vl+\Delta>0$.
In particular the two lattice sums are then over
exactly the same indices. Taylor's formula gives an error
$\ll T^{-1+2\eps}/K$ per summand, using bounded logarithmic
derivatives of $W$ and $|t|(\Delta/(vl))^2\ll T^{-1+2\eps}$.
Each $\Delta$ leaves $O(1+K)$ values of $l$ in its
class. Hence for fixed $d,u,v$ the error after integration
and restoration of \eqref{eq:outerz} is
$\ll T^{-1+O(\eps)}/d$. Summing gives
$\ll T^{-1+O(\eps)}Y^2$. The same proof applies to
the second sum, where $S^{-z}$ is a smooth additional
factor.

Apply Poisson summation on the translated lattice for $y$
in \eqref{eq:approxz}. We can do so after the $t$
integration, which gives rapid decay at zero for each
$\Delta\ne0$. At infinity $W$ gives rapid decay.
For frequency $h\in\ZZ$ this yields, in addition to
\eqref{eq:outerz}, the expression
\begin{equation}\label{eq:poisz}
  \e(-h\Delta\ov v/u)
     \int_\R w(t/T)
     \int_0^\infty y^{-z} W(y^2/R)
                   \e(-h y-\Delta R/y)\frac{\dd y}y\dd t .
\end{equation}
At $y=0$ integrals before averaging in $t$ are understood
as improper oscillatory integrals. The second term uses
$-z$ in place of $z$ with $R^{-z}$ inside the $t$ integral.

\subsect{A second Poisson summation}
For $R>0$ write
\[
     \cE_z(R)=\sum_{\Delta\ne0}
       \int_0^\infty y^{-z} W(y^2/R)
                            \e(-\Delta R/y)\frac{\dd y}y .
\]
This is the zero frequency in \eqref{eq:poisz} before
integration against $w$. We claim that for $|z|<1/2$,
\begin{equation}\label{eq:pairz}
  \cD_z(R)+\cE_z(R)+R^{-z}\big(\cD_{-z}(R)+\cE_{-z}(R)\big)
                         =\zeta(1+z)+R^{-z}\zeta(1-z).
\end{equation}
Indeed, put $b=R/y$. The function
$F(b)=b^{z-1}W(R/b^2)$ for $b>0$, extended by zero
to $b\le0$, has integrable first and second derivatives.
For fixed $R$, the integrals with $\Delta\ne0$ are
$R^{-z}\widehat F(\Delta)$ and are $O_R(|\Delta|^{-2})$
locally uniformly in $z$. This proves holomorphy and
justifies the zero frequency calculation, locally uniformly
also in $R>0$.

First let $\Re z<0$, so $F$ itself is integrable.
By Poisson summation,
\begin{align*}
   R^z\cE_z(R)
    &=\sum_{j\ge1} j^{z-1} W(R/j^2)-\int_0^\infty F(b)\dd b\\
    &=\zeta(1-z)-\cD_{-z}(R)+R^{z/2} e^{z^2/4}/z.
\end{align*}
Here we used $W(x)+W(1/x)=1$ in the sum and the Mellin
transform $e^{s^2}/s$ at $s=-z/2$ in the integral.
Continue this identity to $0<|z|<1/2$ and use it also
at $-z$. The last two Gaussian contributions cancel,
giving \eqref{eq:pairz}, including $z=0$ by continuity.
Inserting \eqref{eq:outerz} gives the main term of
\eqref{eq:moment}.

\subsect{Products of the two frequencies}
For $h\Delta\ne0$, change $t$ to $b=R/y$ in
\eqref{eq:poisz}. The differential $\dd t\,\dd y/y$
is $2\pi uv\dd b\,\dd y$ and the remaining weight,
apart from the exponential, is
\[
           w(2\pi uv y b/T)\,y^{-z}W(y/b).
\]
For the dual sum replace $y^{-z}$ by $y^z(yb)^{-z}$.
On $y\asymp K$ use a smooth partition. We have
$b\asymp T/(UVK)$ and the phase is $-h y-\Delta b$.
By integration by parts in each variable and rapid decay
of $W$, it suffices to take
\begin{equation}\label{eq:freqz}
     0<|h|\le T^\eps/K,\qquad
     0<|\Delta|\le T^\eps UVK/T,\qquad
                   K\le T^\eps\sqrt{T/(UV)}.
\end{equation}
Indeed, rescaled derivatives of any fixed orders are
bounded up to the factor $K^{-\Re z}$ or
$(T/(UVK))^{-\Re z}$ and arbitrary decay in $UVK^2/T$.
The resulting tails are summable also over the dyads
as $K\to0$, by the decay in $|\Delta|T/(UVK)$.
This justifies summation of the nonzero frequencies
and leaves only logarithmically many dyads.

The frequency cutoffs in \eqref{eq:freqz} are common to
all $u,v$ in the two dyads. Restrict to the above rectangle in $y,b$ with fixed
enlargement, independently of $u,v$. Mellin inversion
of $w$ on the imaginary axis separates $u,v$, and the
absolute integral of its transform is finite. At each
point of integration, group by $a=|h\Delta|$, separating
the two signs. Each coefficient of $a$ is bounded by
$2\tau(a)$ by \eqref{eq:freqz}. In particular it need
not be supported on an interval with a linear phase.
The cost of integration, including the factor $1/d$
and up to $T^{o(1)}$, is $T/(dUV)$. It remains to bound
\[
   \sum_{\substack{u\asymp U,\,v\asymp V\\(u,v)=1}}
      b_u b'_v\sum_{a\le A}\nu_a\e(\pm a\ov v/u),\qquad
                       A=T^{2\eps}UV/T ,
\]
where the three sequences are bounded by $T^{o(1)}$
uniformly. Restrict to nonempty blocks so $A\ge1$.
All the complex powers in the separated coefficients
have bounded modulus in the indicated ranges.

Put $X=\max(U,V)$, $\lambda=25/157$ and
$X'=c_3 T^{2\eps/\lambda} X$ with a sufficiently
large absolute $c_3$. Since $X\ll Y/d$ and
$Y^{2-\lambda}\le T$, we have $A\le(X')^\lambda$.
This small enlargement of the external scale handles
the truncation even at the endpoint in
Theorem~\ref{th:moment}. We claim the bound
\begin{equation}\label{eq:applyz}
        \ll T^{o(1)}\sqrt{UV A}\ (X')^{1-\lambda/2}.
\end{equation}
For $U\le V$ and $U\ge (X')^{2/3}$ apply
Theorem~\ref{th:any} with external scale $X'$, interval
length $Z\asymp U$ and multiplier $\pm1$. For $U>V$
reverse the inverse by reciprocity. Replacing the
additional phase by $1$ costs at most
$T^{o(1)}A^2$ since its argument is $\ll A/(UV)$.
If $\min(U,V)<(X')^{2/3}$ use the trivial bound, as
$UV A\le (X')^{5/3+\lambda}\le (X')^{2-\lambda}$.

Combining \eqref{eq:applyz} with the integration cost
gives
\[
   \ll T^{1/2+2\eps/\lambda+o(1)}
       \frac{Y^{1-\lambda/2}}{d^{2-\lambda/2}} .
\]
Sum in $d$ and over the dyads and use the fact that
$\eps$ can be arbitrarily small. This proves
\eqref{eq:moment} since $1-\lambda/2=289/314$ and
$1/(2-\lambda)=157/289$.

%% file: references.tex
\subsect{Acknowledgement}
I thank Runbo Li for the question about ranges of Type~II
sums in a fixed residue class beyond the square-root level
for general moduli that motivated this investigation.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, computations
and internal reviews. The proofs are proposed arguments.
The file \texttt{Pairs.lean} (Lean 4.35.0) gives formal
proofs for selected steps, including the count of solutions
of the two linear congruences, identities for lifted inverses
and comparisons of exponents. The script
\texttt{pairs\_checks.py} tests finite examples with exact
arithmetic. The analytic estimates and main theorems
have no formal verification here. No part is claimed to have been
verified and understood by a human.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.7pt}\selectfont
\interlinepenalty=10000

\endgroup

%% file: pairs.bbl
\begin{thebibliography}{99}
\setlength{\itemsep}{2.7pt}
\raggedright
\bibitem{Arzeno}
L.~Arzeno, \emph{A double spectral large sieve for trilinear
Kloosterman fractions, unbalanced convolutions, and the twisted second
moment of $\zeta(\tfrac12+it)$ up to $T^{164/303}$}, version 1.1.0,
Zenodo, 2026. \doi{10.5281/zenodo.25544864}.

\bibitem{ArzenoHecke}
L.~Arzeno, \emph{Hecke-separated double spectral large sieve for
prime-twisted Kloosterman fractions and the twisted second moment of
Dirichlet $L$-functions up to $q^{1081/2112}$}, Zenodo, 2026.
\doi{10.5281/zenodo.25540632}.

\bibitem{BCfractions}
S.~Bettin and V.~Chandee, \emph{Trilinear forms with Kloosterman
fractions}, Adv. Math. \textbf{328} (2018), 1234--1262.
\doi{10.1016/j.aim.2018.01.026}.

\bibitem{BCR}
S.~Bettin, V.~Chandee and M.~Radziwi\l\l, \emph{The mean square of the
product of the Riemann zeta-function with Dirichlet polynomials}, J.
Reine Angew. Math. \textbf{729} (2017), 51--79.
\doi{10.1515/crelle-2014-0133}. Cited version \arp{1411.7764v1}.

\bibitem{BBram}
V.~Blomer and F.~Brumley, \emph{On the Ramanujan conjecture over
number fields}, Ann. of Math. (2) \textbf{174} (2011), 581--605.
\doi{10.4007/annals.2011.174.1.18}. Cited version \arp{1003.0559v4}.

\bibitem{DI82}
J.-M.~Deshouillers and H.~Iwaniec, \emph{Kloosterman sums and Fourier
coefficients of cusp forms}, Invent. Math. \textbf{70} (1982),
219--288. \doi{10.1007/BF01390728}.

\bibitem{DRZ}
A.~Dong, N.~Robles and D.~Zeindler, \emph{Bilinear forms with
Kloosterman fractions and applications}. \arp{2601.00292v3}.

\bibitem{DFIfr}
W.~Duke, J.~Friedlander and H.~Iwaniec, \emph{Bilinear forms with
Kloosterman fractions}, Invent. Math. \textbf{128} (1997), 23--43.
\doi{10.1007/s002220050135}.

\bibitem{Fou84}
\'E.~Fouvry, \emph{Autour du th\'eor\`eme de Bombieri--Vinogradov},
Acta Math. \textbf{152} (1984), 219--244. \doi{10.1007/BF02392198}.

\bibitem{Fou87}
\'E.~Fouvry, \emph{Autour du th\'eor\`eme de Bombieri--Vinogradov.
II}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{20} (1987), 617--640.
\doi{10.24033/asens.1547}.

\bibitem{FRunbalanced}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Level of distribution of
unbalanced convolutions}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{55} (2022), 537--568. \doi{10.24033/asens.2501}. Cited version
\arp{1811.08672v1}.

\bibitem{FRbalance}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Another application of Linnik's
dispersion method}. Cited version \arp{1812.00562v2}.

\bibitem{GKdensity}
K.~Golubev and A.~Kamber, \emph{On Sarnak's density conjecture and its
applications}. Cited version \arp{2004.00373v2}.
\doi{10.1017/fms.2023.40}.

\bibitem{GKSectors}
L.~Grimmelt and J.~Merikoski, \emph{Weighted averages of
$\mathrm{SL}_2(\mathbb{R})$ automorphic kernel, Part I:
non-oscillatory functions}. \arp{2505.00489v2}.

\bibitem{GQ}
L.~Grimmelt and J.~Merikoski, \emph{On the greatest prime factor and
uniform equidistribution of quadratic polynomials}.
\arp{2505.00493v2}.

\bibitem{HumphriesDensity}
P.~Humphries, \emph{Density theorems for exceptional eigenvalues for
congruence subgroups}, Algebra Number Theory \textbf{12} (2018),
1581--1610. \doi{10.2140/ant.2018.12.1581}. Cited version
\arp{1609.06740v4}.

\bibitem{IwaniecSpectral}
H.~Iwaniec, \emph{Spectral Methods of Automorphic Forms}, second
edition, Grad. Stud. Math. \textbf{53}, American Mathematical Society,
2002. \doi{10.1090/gsm/053}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, Amer. Math.
Soc. Colloq. Publ. \textbf{53}, 2004. \doi{10.1090/coll/053}.

\bibitem{Kim}
H.~H.~Kim, \emph{Functoriality for the exterior square of
$\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$}, with
Appendix~1 by D.~Ramakrishnan and Appendix~2 by H.~H.~Kim and
P.~Sarnak, J. Amer. Math. Soc. \textbf{16} (2003), 139--183.
\doi{10.1090/S0894-0347-02-00410-1}.

\bibitem{PSieve}
A.~Pascadi, \emph{Large sieve inequalities for exceptional Maass forms
and the greatest prime factor of $n^2+1$}, Forum Math. Pi \textbf{14}
(2026), e8. \doi{10.1017/fmp.2026.10025}. Cited version
\arp{2404.04239v3}.

\bibitem{Pascadi}
A.~Pascadi, \emph{Non-abelian amplification and bilinear forms with
Kloosterman sums}, Geom. Funct. Anal. \textbf{36} (2026), 1174--1243.
\doi{10.1007/s00039-026-00746-0}. Cited version \arp{2511.08445v2}.

\bibitem{PascadiFractions}
A.~Pascadi, \emph{Sums of Kloosterman fractions and applications}.
\arp{2611.34917v1}.

\bibitem{Pouly2026Levels}
B.~Pouly, \emph{A large sieve for differences of products and triple
convolutions in arithmetic progressions}. Zenodo, 2026.
\doi{10.5281/zenodo.25514796}.

\bibitem{Pouly2026SlopesVtwo}
B.~Pouly, \emph{Kloosterman fractions with a moving numerator and
balanced products in arithmetic progressions}, version 2. Zenodo,
2026. \doi{10.5281/zenodo.25505581}.

\bibitem{Pouly2026Fibres}
B.~Pouly, \emph{Short factors in convolutions over densely divisible
moduli}. Zenodo, 2026. \doi{10.5281/zenodo.25557527}.

\bibitem{PR}
K.~Pratt and N.~Robles, \emph{Perturbed moments and a longer mollifier
for critical zeros of $\zeta$}, Res. Number Theory \textbf{4} (2018),
article 9. \doi{10.1007/s40993-018-0103-4}. Cited version
\arp{1706.04593v3}.

\bibitem{SX}
P.~Sarnak and X.~X.~Xue, \emph{Bounds for multiplicities of
automorphic representations}, Duke Math. J. \textbf{64} (1991),
207--227. \doi{10.1215/S0012-7094-91-06410-0}.

\bibitem{WrightI}
T.~Wright, \emph{Trilinear Kloosterman fractions I: partially fixed
moduli and unbalanced convolutions}, Int. J. Number Theory, published
online in 2026. \doi{10.1142/S1793042127500035}. Cited version
\arp{2604.25177v2}.

\bibitem{WrightII}
T.~Wright, \emph{Trilinear Kloosterman fractions II: subdyadic
intervals and nearly balanced convolutions}. \arp{2608.27732v1}.

\end{thebibliography}
